\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\DeclareFontFamilySubstitution{TS1}{cmr}{lmr}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,
  citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\B}{\mathfrak b}
\newcommand{\U}{\mathcal U}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Sch}{\mathcal S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\om}{\omega}
\newcommand{\wh}{\widehat}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pv}{\operatorname{p.v.}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\crit}{s_*}
\newcommand{\mc}{\mathfrak m}
\newcommand{\LL}{\Lambda}
\newcommand{\PP}{\mathcal P}
\newcommand{\mass}[1]{\left\langle #1\right\rangle}
\newcommand{\IR}{\mathcal I}
\newcommand{\test}{\mathcal T}
\newcommand{\br}{\mathcal R}
\newcommand{\vd}{\vartheta}
\newcommand{\D}{\mathcal D}

\DeclareMathOperator{\rad}{rad}
\hypersetup{pdftitle={Optimal sieve bounds and the parity problem in the critical range},
 pdfauthor={Huixi Li},pdfsubject={Sieve methods}}
\title{Optimal sieve bounds and the parity problem in the critical range}
\author{Huixi Li\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin, China.\\ E-mail\quad lihuixi@nankai.edu.cn.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove $\beta(2)<4-1/300$ for the sifting limit. We also obtain
$\beta(\kappa)=2\kappa-c_*\kappa^{1/3}
+o(\kappa^{1/3})$ as $\kappa\to\infty$, with $1/3<c_*<2/3$.
We then study the mass on primes of a sequence $0\le a_n\le1+D$
given estimates for the divisibility sums of $a_n$ and
$\mu(n)a_n$ through every fixed exponent below $1/2$.
In the latter sums we allow moduli with at most
$2\ell+s\ell^{1/3}$ distinct prime factors, where $\ell=\log\log X$.
For $20/23\le D\le23/20$ we determine the interval of limiting
prime masses and attain each value by a single sequence with
values in $\{0,1+D\}$. The lower endpoint is positive if and only if
$s>s_D$, where $s_D$ increases strictly with $D$.
\end{abstract}

{\small
\par}

\section{Introduction}

Brady~\cite[p.~3 and Conjecture~1]{Brady} asked in 2017 whether
the sifting limit $\beta(\kappa)$ can be less than $2\kappa$ in
any dimension $\kappa>1$. He conjectured that the difference
$2\kappa-\beta(\kappa)$ is at least a positive constant times
$\kappa^{1/3}$ for all sufficiently large $\kappa$.
We answer the first question in dimension two. Our proof in
large dimension leads to a question about the parity problem.
How does the amount of M\"obius cancellation needed to detect
primes depend on the upper bound for the weights?

The sifting limit measures how far one can sieve while retaining a
positive lower bound from estimates for divisibility sums.
The linear sieve and Selberg's parity examples give $\beta(1)=2$.
See Ford~\cite[pp.~37--38]{Ford}.

Let $\cA=(a_n)_{n\geq 1}$ be a sequence of nonnegative real numbers
with finite support. For $z\geq 2$, put
\begin{equation*}
 P(z)=\prod_{p\leq z}p,\qquad
 S(\cA,z)=\sum_{(n,P(z))=1}a_n,
\end{equation*}
where $p$ always denotes a prime. For $X>0$ and a multiplicative
function $g$ with $g(1)=1$ and $0\leq g(p)<1$, write
\begin{equation*}
 A_d=\sum_{d\mid n}a_n=Xg(d)+r_d\quad(d\mid P(z)),\qquad
 V(z)=\prod_{p\leq z}(1-g(p)).
\end{equation*}
We say that the sieve has dimension at most $\kappa$ if, for some
constant $B>0$,
\begin{equation}\label{e:dim}
 \prod_{w\leq p\leq y}(1-g(p))^{-1}
 \leq \left(\frac{\log y}{\log w}\right)^\kappa
      \exp\left(\frac{B}{\log w}\right)
 \quad(2\leq w\leq y\leq z).
\end{equation}
Following Ford~\cite[Definition 2]{Ford}, we denote by $\beta(\kappa)$
the infimum of the numbers $u>0$ having the following property.
For every $B>0$ there is a constant $c=c(\kappa,B,u)>0$ such that
\begin{equation}\label{e:def}
 S(\cA,z)\geq cXV(z)-
       \sum_{\substack{d\mid P(z)\\d\leq z^u}}|r_d|
\end{equation}
for all sufficiently large $z$ and all $\cA,X,g$ satisfying
\eqref{e:dim}. In particular, the support of $\cA$ need not be
contained in $[1,X]$.

Diamond, Halberstam and Richert~\cite{DHR} developed a
combinatorial sieve for dimensions exceeding one. For the
computation of the sieve functions see Diamond and
Halberstam~\cite{DH}, with a contribution by Galway.
Brady~\cite[Section~4]{BradyIter} reported numerical improvements
in dimension $3/2$ by modifying Buchstab iteration.
In dimension two Ford~\cite[Table~1]{Ford} records the upper
bound $4.2665$.

\begin{theorem}\label{thm:two}
We have $\beta(2)<4-1/300$.
\end{theorem}

For large $\kappa$, Selberg~\cite{Selberg} obtained
$\beta(\kappa)\le 2\kappa+0.4454$, as recorded by
Ford~\cite[p.~38]{Ford}. In a model of Selberg the sieving
primes have nearly equal logarithms. The logarithm of a divisor
can then be replaced by its number of prime factors, and the
problem reduces to one about polynomials on the nonnegative
integers. Brady~\cite[Theorem~21 and Corollary~3]{Brady}
proved a lower bound of cube root order for the saving in
this model. His upper bound for the model
gives $\beta(\kappa)\ge(2/\e-o(1))\kappa$ for the ordinary
sieve. See also Brady~\cite[Theorem~1 and Corollary~1]{BradyModel}.

For independent events of small probability and comparable costs,
Murakami~\cite[Theorem~1.1]{Murakami} determined the leading term
of the least level admitting a lower bound of positive mean.
Together with Selberg's upper bound his result implies
$\beta(\kappa)\sim2\kappa$, as we show in Section~\ref{sec:finite}.

For $u>1$ let $f_\kappa(u)$ be the supremum
of all $a$ such that for every $B>0$ and all sufficiently large $z$,
under \eqref{e:dim},
\begin{equation*}
 S(\cA,z)\ge aXV(z)-C\sum_{\substack{d\mid P(z)\\d\le z^u}}|r_d|,
\end{equation*}
where $C$ may depend on $\kappa,B,u,a$. An infimum, the opposite
inequality and a plus sign define $F_\kappa(u)$.
If $f_\kappa(u)>0$, multiplying the lower bound by a sufficiently
small positive constant gives \eqref{e:def}, since $S(\cA,z)\ge0$.

For $s\in\R$ let $\cB_s$ be the set of even entire functions $b$,
real on the real axis, satisfying
\begin{equation}\label{e:class}
 |b(x+\ii y)|\le
        \exp\left(\left(2x^2-\tfrac23 y^2-s\right)|y|\right)
              \qquad (x,y\in\R).
\end{equation}
Put
\begin{equation*}
       \B(s)=\max_{b\in\cB_s}b(0),\qquad
       \crit=\sup\{s\in\R:\B(s)=1\}.
\end{equation*}

\begin{theorem}\label{thm:large}
Put $c_*=-\crit/3^{1/3}$. Then $1/3<c_*<2/3$ and, as $\kappa$
tends to infinity through real values,
\begin{equation*}
       \beta(\kappa)=2\kappa-c_*\kappa^{1/3}+o(\kappa^{1/3}).
\end{equation*}
For $L=2\kappa+s(\kappa/3)^{1/3}$ we have, uniformly for $s$ in
compact intervals,
\begin{equation*}
       f_\kappa(L)=1-\B(s)+o(1),\qquad
       F_\kappa(L)=1+\B(s)+o(1).
\end{equation*}
For each fixed $s<\crit$ we have $f_\kappa(L)=0$ for all
sufficiently large $\kappa$.
\end{theorem}

Using a similar argument based on the Airy transform,
Chen~\cite[Theorems~3.1, 4.1 and~4.2]{Chen} independently obtained
the same expansion for $\beta(\kappa)$, the symmetric limits in
Theorem~\ref{thm:finite} and, under Brady's individual bounds
on the remainders, the same limiting sieve functions.

For $s<\crit$ we construct examples with $S(\cA,z)=0$ and
$r_d=0$ for every $d\mid P(z)$ with $d\le z^L$.
This gives the lower bound for $\beta(\kappa)$.

Lemmas~\ref{l:threshold} and~\ref{lem:envelope} describe the transition.
We have $\B(s)=1$ for $s\le\crit$. For $s\ge\crit$ the unique
maximizer is $b(u)=H(s-u^2)$, where $H$ is a real entire function
independent of $s$. It decreases strictly from one to zero on
$[\crit,\infty)$, with $H'(\crit)=0$ and $H''(\crit)<0$. Thus
\begin{equation*}
  1-\B(\crit+t)=-\tfrac12 H''(\crit)t^2+O(t^3)\qquad(t\to0^+).
\end{equation*}
At the other end, Section~\ref{sec:tail} gives
\begin{equation*}
 \B(s)=\left(\tfrac12+O(s^{-1/2})\right)\e^{-2s^{3/2}/3}
                   \qquad(s\to+\infty).
\end{equation*}
Here the limit in $\kappa$ is taken first.

We give an application to gaps between integers avoiding
prescribed residue classes. Exclude at most $k$ classes modulo
each of $r$ distinct primes, leaving at least one class at each
prime. Let $J_k(r)$ be the least length of an interval of consecutive
integers guaranteed to contain an integer avoiding all the
excluded classes. For $k=1$ see Iwaniec~\cite{Iwaniec}
and Brady~\cite[Chapter~8]{Brady}. For $k=2$ this is the maximum
over moduli having $r$ distinct prime factors of the paired
Jacobsthal function of Ziller and Morack~\cite[Definition~2.1]{ZM}.
The Chinese remainder theorem writes the classes as $-a,-b$ with
$a-b$ even, repeating or adding a class if necessary. For explicit
bounds see Weeks~\cite{Weeks}. For classes arising from a fixed
sum or a fixed shift see
Salazar~\cite{Salazar} and Arzeno~\cite[Theorem~1.1]{Arzeno}.
We obtain
\begin{equation*}
 J_2(r)\ll r^{4-1/300},\qquad
 \limsup_{r\to\infty}\frac{\log J_k(r)}{\log r}
       \le 2k-c_* k^{1/3}+o(k^{1/3})\quad(k\to\infty).
\end{equation*}

In fact $J_k(r)\ll_{k,v}r^v$ for fixed $v>\beta(k)$. Choose
$\beta(k)<u<v$ and put $Y=\lceil r^v\rceil$, $z=r(\log(2r))^{k+1}$.
Replace each integer in the interval by the product of the
$p\le z$ at which it lies in an excluded class. Write $\nu_p$
for the number of these classes modulo $p$ and $\om(d)$ for the
number of distinct prime factors of $d$. Counting the products
with multiplicity gives $X=Y$, $g(p)=\nu_p/p$ and
$|r_d|\le k^{\om(d)}$ by the Chinese remainder theorem.
Mertens' theorem gives \eqref{e:dim} and
$V(z)\gg_k(\log z)^{-k}$. Bounding $k^{\om(d)}$ by the number of
ordered factorizations into $k$ positive integers gives
$\sum_{d\le z^u}k^{\om(d)}\ll_k z^u(\log z)^{k-1}=o(YV(z))$.
The remaining primes remove at most $kr(Y/z+1)=o(YV(z))$ integers
since $v>\beta(k)\ge\beta(1)=2$. Thus \eqref{e:def} suffices for
large $r$. For bounded $r$ use inclusion and exclusion with error
at most $(k+1)^r$ and density bounded below in terms of $k,r$.

We turn to the parity problem.
Bombieri~\cite{Bombieri} introduced the asymptotic sieve in 1976.
As Ford~\cite{FordAsym} records, Hooley proposed supplementing
divisor estimates for a nonnegative sequence $a_n$ by cancellation
of $a_n\mu(n)$ on multiples of $d$, where $\mu$ is the
M\"obius function. Ford and Maynard~\cite{FordMaynard} study
optimal bounds for the mass on primes under Type I and Type II
estimates. Here the signed sums test divisibility without specifying
the relative sizes of the factors.

One way to restrict these tests is to bound $d$. Aquila~\cite{AqH} constructed examples with
no primes for twisted exponents below $4/15$ in the presence
of additional Type II estimates. With ordinary estimates up
to the square root and twisted exponent $1/2-h$, the least
upper bound on the weights permitting complete removal of the
primes is $h^{-1+o(1)}$ as $h\downarrow0$, by Aquila~\cite{Aq}.
With ordinary estimates through every exponent below one and
$0\le a_n\le2$, Reichardt~\cite[Proposition~B]{Reich} obtained
an asymptotic formula on primes from twisted estimates at any
fixed positive exponent. In answer to a question of
Reichardt~\cite[p.~8]{Reich}, Kovacich~\cite[Theorem~1 and
Corollary~2]{Kovacich} showed that for any prescribed
$E(X)=X^{o(1)}$ one can have cancellation for all $d\le E(X)$
and still have $a_p=0$ at every prime, even for a single
sequence with values in $\{0,2\}$.

We restrict the number of distinct prime factors of $d$.
For each fixed $s$ in the next theorem, the permitted moduli
have density tending to one by the normal order of $\om(d)$.
Even so, all primes can have weight zero.

If $0\le a_n\le1+D$, $a_n-1$ lies in
$[-1,D]$. We therefore allow different bounds on the two sides
of zero in the extremal problem. For $D>0$ put
\begin{equation}\label{eq:profileD}
 \B_D(s)=\max\{b(0): b\in\max(1,D)\cB_s,\
                     -D\le b(u)\le1\ (u\in\R)\}.
\end{equation}
In particular $\B_1=\B$.
Write $s_D$ for the largest $s$ such that $\B_D(s)=1$.
Thus $s_1=\crit$. For weights $a=(a_n)_{n\le X}$ put
\begin{equation*}
          P_X(a)=\frac1X\sum_{p\le X}a_p\log p .
\end{equation*}
The range of the ordinary divisor estimates affects the
construction of examples. For $1/2\le\gamma\le1$ and a sufficiently large
absolute constant $C_1$ put
\begin{equation*}
 \eta_\gamma=
   \begin{cases}
       3/20 & (\gamma=1/2),\\
       \exp(-C_1/(1-\gamma)) &(1/2<\gamma<1),\\
       0&(\gamma=1).
   \end{cases}
\end{equation*}

\begin{theorem}\label{thm:flat}
Let $\ell=\log\log X$ and $K=2\ell+(s+o(1))\ell^{1/3}$ for fixed
$s\in\R$. Suppose $(1+\eta_\gamma)^{-1}\le D\le1+\eta_\gamma$.
Among the weights $0\le a_n\le1+D$ satisfying
\begin{align*}
 \sum_{d\le X^\sigma}
  \left|\sum_{\substack{n\le X\\d\mid n}}a_n-X/d\right|
    &\ll_{\sigma,A} X(\log X)^{-A}
                         &&(0<\sigma<\gamma,\ A>0),\\
 \sum_{\substack{d\le X^\sigma\\\om(d)\le K}}
    \left|\sum_{\substack{n\le X\\d\mid n}}a_n\mu(n)\right|
    &=o(X/\log X)        &&(0<\sigma<1/2),
\end{align*}
the set of possible limits of $P_X(a)$ is precisely
\begin{equation}\label{eq:caprange}
        [\,1-\B_D(s),\,1+D\B_{1/D}(s)\,].
\end{equation}
The bounds hold even for weights depending on $X$. For each
prescribed $K(X)$ as above every value in the interval is attained
by a single sequence with values in $\{0,1+D\}$. Its signed sums
satisfy the second estimate with arbitrary logarithmic savings
for every $0<\sigma<1$. If $s<s_D$, the lower endpoint can be
attained with $a_p=0$ at every prime.
\end{theorem}

When $\gamma=1/2$ the range is $20/23\le D\le23/20$.
By Theorem~\ref{th:Dlimit}, $s_D$ is strictly increasing in $D$.
Fix $1<D\le23/20$ and $\crit<s<s_D$. With the same moduli
and the same estimates, the bound $a_n\le2$ forces
$\liminf P_X(a)>0$, whereas $a_n\le1+D$ allows $a_p=0$
at every prime. For each limit $\alpha$ in \eqref{eq:caprange}
the sequence constructed in the theorem gives a set
$\{n:a_n=1+D\}$ of
density $1/(1+D)$ and relative density $\alpha/(1+D)$ among
the primes, by partial summation.

In Theorem~\ref{th:recover} we count only prime factors in a set
$\Q$ and allow each $q\in\Q$ a cost $c_q\in[c_0,1]$ with $c_0>0$
fixed. The two sums governing the transition are
$\sum_{q\in\Q}c_q/q$ and $\sum_{q\in\Q}c_q^3/q$.
The sum $\sum_{q\in\Q}1/q$ may tend to infinity arbitrarily slowly.
Unequal costs require an additional divisor weight in the signed
estimate.

Theorem~\ref{thm:finite} explains both scales. Its critical
level is $2m+sW^{1/3}$, where $m,W$ are the first and third
cumulants of a weighted sum of independent Bernoulli variables
with each probability capped at $1/2$. In the ordinary sieve,
integrating $t$ and $t^3$ against $\kappa\dd t/t$ on $(0,1]$
gives $m=\kappa$ and $W=\kappa/3$. In Theorem~\ref{thm:flat}
each prime counts once and occurs with probability $1/(p+1)$
in the squarefree model. Its contribution to each cumulant is
$1/p+O(1/p^2)$. After the truncation in Section~\ref{sec:twisted}
both cumulants are $\ell+o(\ell^{1/3})$.

\subsection*{Outline of the proofs}

Following Brady~\cite[Chapter~6]{Brady}, we represent $p$ by a
point of size $\log p/\log z$. A weight of level $L$ tests for
subsets of total size at most $L$. To prove optimality we vary
the mass of the empty set while preserving these tests.
For the corresponding problem with prescribed factorial moments
see Brady~\cite{Poisson}.

In dimension two we modify the lower square of
Selberg~\cite{Selberg}. For computations with the
$\Lambda^2\Lambda^-$ sieve in dimensions two through ten see
Franze~\cite{Franze}. Blight~\cite[Sections~2.5.2--2.7]{Blight}
modified the lower weight to account for products of up to three
primes. In \eqref{eq:two-weight} the coefficient of the first
square is $1-|T|/4$. Thus only configurations $T$ of one, two
or three points need attention. For each $x\in T$ we subtract a
square on $T\setminus\{x\}$ whose factor has level at most
$(4-x)/2$. We impose equality on singletons. To control pairs
and triples we use both the sum of the remaining points and
the sum of their squares. Extending the Poisson process to
$(0,2]$ makes the truncated moments polynomial. The resulting
weight has strictly positive integral at level four, leaving
room to enlarge the interval and rescale.

For large $\kappa$ we first minimize the absolute mass of a
polynomial off the empty set, with value one there. To obtain
a lower weight we subtract a square at each nonempty set $U$
where the polynomial is positive. The available level depends
on $U$. Lemma~\ref{lem:repair} removes the sets for which too
little level or variance remains. On the other sets the
normalized integral of the square is $2+o(1)$. The identity
$x-2x_+=-|x|$, where $x_+=\max(x,0)$, explains why the same
extremum occurs in both sieve bounds.

We form the polynomial from a symmetrized product of the
transforms of a function and its primitive. In the double
Fourier integral, Lemma~\ref{lem:overlap} concentrates the
frequencies near the diagonal. The real quadratic terms give
the normalization. In the phase the linear term gives twice
the mean, and the next term is cubic. Scaling by $W^{1/3}$
leaves the multiplier $\exp(2\ii t^3/3)$. The level restricts
the Fourier support on one side. Lemma~\ref{l:Fourier} converts
this restriction into the growth bound \eqref{e:class}.

For the reverse bounds we perturb the product measure by a
product of translations on the unselected coordinates. This
gives exact cancellation on each permitted test and the same
cubic phase. Lemma~\ref{l:realize} supplies a smooth function
with the required support by means of the Airy transform.
To make the empty mass exactly zero we must distinguish the
empty set from nonempty sets of arbitrarily small total size.
The difference quotient in \eqref{eq:smallrho} gives the
strict inequality needed for this step.

For the signed sums write a squarefree integer as $du$, where
$d$ is the product of its small prime factors in $\Q$.
We apply a polynomial $P$ to $d$ and pair divisors of $u$
with their complements to detect when $u$ is prime. The multiplier of
$a_{du}-1$ is $\mu(d)P(d)$. Since $-1\le a_{du}-1\le D$,
the largest possible contribution is
$\ell_D(\mu(d)P(d))$ in the notation of \eqref{eq:loss}.
Reversing the sign interchanges the two bounds and replaces
$D$ by $1/D$ after rescaling.

The divisors of $u$ also count towards the level. We retain
the Fourier factors for primes outside $\Q$ until we take
absolute values. This permits $\sum_{q\in\Q}1/q$ to grow
arbitrarily slowly. For equal costs Lemma~\ref{lem:newton}
removes the divisor weight. A mean square estimate controls
the interval where the two ranges of divisors meet.

For the examples on the integers we adapt the construction
of Aquila~\cite[Sections~8--9]{Aq}. A signed sum over
permutations permits a larger change on primes than on products
of several large primes. Their distribution depends on the
product of the small primes removed. Lemma~\ref{lem:logcorr}
cancels additional logarithmic moments so that we can absorb
this dependence by Taylor expansion. We then round the weights
and join successive intervals to obtain a single sequence.

\subsection*{Organization of the paper}
Section~\ref{sec:finite} gives the finite problem.
Sections~\ref{sec:lemmas}--\ref{sec:upper} solve it, and
Section~\ref{sec:weights} deduces Theorem~\ref{thm:large}.
The proof in dimension two is independent of the limiting
argument. It uses the definition \eqref{eq:flevel}, the measure
in \eqref{eq:mass}, Lemma~\ref{lem:transfer} and
Section~\ref{sec:two}. Sections~\ref{sec:twisted}
and~\ref{sec:complement} prove the bounds in
Theorem~\ref{th:recover}. Section~\ref{sec:asymsharp} gives
the examples and deduces Theorem~\ref{thm:flat}.

\section{A problem on subsets}\label{sec:finite}

Let $I$ be a finite set. Assign to $i\in I$ a number $0<t_i\le1$
and a probability $0<p_i<1$. For $T\subseteq I$ write
\begin{equation*}
 t_T=\sum_{i\in T}t_i,\qquad
 \sigma(T)=\prod_{i\in T}p_i\prod_{i\notin T}(1-p_i),\qquad
 \nu(T)=\frac{\sigma(T)}{\sigma(\varnothing)}
       =\prod_{i\in T}\frac{p_i}{1-p_i}.
\end{equation*}
Write $\mass{F}=\sum_T\nu(T)F(T)$ in this section and in the proof
of the finite result. A function $P$ has level at most $L\ge0$ if
\begin{equation}\label{eq:flevel}
 P(T)=\sum_{J\subseteq T}b(J),\qquad b(J)=0\quad(t_J>L).
\end{equation}
The coefficients are unique by inversion. The level of a product is
at most the sum of the levels, since $t_{J\cup J'}\le t_J+t_{J'}$.
Let $e_0$ denote the indicator of the empty set.

There are three extremal problems. Denote by $f(L)$ the maximum of
$\mass P$ for $P\le e_0$, and by $F(L)$ the minimum for $P\ge e_0$,
in both cases at level at most $L$. For $D>0$ put
\begin{equation}\label{eq:loss}
 \ell_D(x)=D x_++(-x)_+,\qquad
 E_D(L)=\min_{P(\varnothing)=1}
  \sum_{T\ne\varnothing}\nu(T)\ell_D\big((-1)^{|T|}P(T)\big),
\end{equation}
again at level at most $L$. In particular $E_1$ minimizes the sum
of absolute values away from the empty set. All polynomials are real.

There is a useful interpretation of the first two problems.
Vary the nonnegative masses $\nu(T)c(T)$ subject to
\begin{equation}\label{eq:fixed}
 \sum_{T\supseteq J}\nu(T)(c(T)-1)=0
                    \qquad(t_J\le L).
\end{equation}
The range of $c(\varnothing)$ is $[f(L),F(L)]$ by finite linear
programming duality. We shall give explicit examples attaining
the asymptotic endpoints with $0\le c\le2$.

For the third problem let $-D\le A(T)\le1$ and require
\begin{equation*}
       \sum_{T\supseteq J}(-1)^{|T|}\nu(T)A(T)=0
                                  \qquad(t_J\le L).
\end{equation*}
The largest possible $A(\varnothing)$ is $\min(1,E_D(L))$.
To see this, first omit the bounds at the empty set. The multiplier
of $A(\varnothing)$ in a linear combination of the constraints
must be one, so the coefficients of the combination give a
polynomial $P$ as in \eqref{eq:loss}. Maximizing each remaining
term $-(-1)^{|T|}A(T)P(T)$ gives precisely the loss in that
formula. Finite duality gives equality, and scaling towards zero
restores the omitted bounds. The least possible value follows by
replacing $A$ by $-A/D$. Thus the lower endpoint is $-D\min(1,E_{1/D}(L))$.

Suppose $\sum_i p_i\to\infty$, $\max_i p_i\to0$ and $a\le t_i\le1$
for some fixed $a>0$. Murakami~\cite[Theorem~1.1]{Murakami}
proved that the least $L$ with $f(L)>0$ is
$(2+o(1))\sum_i p_it_i$. He obtained the same leading term
for approximation of $e_0$ with any fixed relative $L^1$ error
in $(0,1)$. To apply the first assertion to the ordinary sieve, fix
$0<a<1$ and take the primes $z^a<p\le z$ as coordinates, with
probabilities $g(p)=\kappa/p$ and costs $\log p/\log z$.
Put $g(p)=0$ elsewhere. For each $\kappa$ and sufficiently large
$z$, Mertens' theorem gives \eqref{e:dim} with $B$ depending
only on $\kappa$. The sum of the probabilities is asymptotic
to $\kappa\log(1/a)$ and the mean cost to $(1-a)\kappa$.
Thus for each $0<\eps<1$ and all sufficiently large $\kappa$
we have $f(L)=0$ at $L=(2-\eps)(1-a)\kappa$ for all sufficiently
large $z$ depending on $\kappa$. Otherwise we could take
$\kappa\to\infty$ along exceptions with $z^a/\kappa\to\infty$,
contrary to the stated asymptotic for the least level. Give the integer $\prod_{p\in T}p$
mass $\sigma(T)c(T)$, taking $c(\varnothing)=0$ in \eqref{eq:fixed}.
Then $X=1$, $r_d=0$ for $d\mid P(z)$ with $d\le z^L$, and
$S(\cA,z)=0$. Hence $\beta(\kappa)\ge L$. Letting $\eps$ and
$a$ tend to zero gives
$\liminf_{\kappa\to\infty}\beta(\kappa)/\kappa\ge2$.

For the centering and scaling put
\begin{equation}\label{eq:mw}
 q_i=\min(p_i,1/2),\qquad
 m=\sum_i q_it_i,\qquad
 W=\sum_i q_i(1-q_i)(1-2q_i)t_i^3,\qquad r=W^{1/3}.
\end{equation}
Thus $m,W$ are the first and third cumulants of the sum of the
$t_i$ selected independently with probabilities $q_i$.
The asymmetric problem uses $\B_D$ as in \eqref{eq:profileD}.

For $D=1$ the last limit below follows from the first two and
their realization with $0\le c\le2$. Taking
$c(T)=1-(-1)^{|T|}A(T)$ gives $\min(1,E_1(L))\to\B(s)$
by duality. Dividing an optimal majorant by its value at the
empty set gives $E_1(L)\le F(L)-1$. For $D\ne1$ the two
parities impose different bounds on $c(T)$, and we treat
$E_D$ directly.

\begin{theorem}\label{thm:finite}
Suppose $r\to\infty$ and $L=2m+(s+o(1))r$ for a fixed $s\in\R$.
Then for each fixed $D>0$,
\begin{equation*}
 f(L)\to1-\B(s),\qquad F(L)\to1+\B(s),\qquad E_D(L)\to\B_D(s).
\end{equation*}
The first two limits can be attained in \eqref{eq:fixed} with
$0\le c\le2$. If $s<\crit$, one can take $c(\varnothing)=0$
or $2$ exactly, and $f(L)=0$ for all sufficiently large $r$.
For each $D>0$ and $s<s_D$, we have $E_D(L)\ge1$ for all
sufficiently large $r$.
\end{theorem}

No bound on the variance in terms of $W$ is required. In particular
the theorem applies when many $p_i$ are close to $1/2$.
To see the reason for the minimum in \eqref{eq:mw}, let
$I_0=\{i:p_i\ge1/2\}$. A weight on $I\setminus I_0$ can be multiplied
by $\ind_{T\cap I_0=\varnothing}$, adding $t_{I_0}$ to its level
and preserving each objective. Conversely, if a function $Z$ is
orthogonal to all tests \eqref{eq:flevel} on $I\setminus I_0$ at
level $L-t_{I_0}$, then
\begin{equation}\label{eq:heavy}
 Z(T\setminus I_0)\prod_{i\in T\cap I_0}\frac{-(1-p_i)}{p_i}
\end{equation}
is orthogonal at level $L$ on $I$. A coordinate of $I_0$ missing
from $J$ gives a zero factor in the sum over $T\supseteq J$.
After the parity sign is removed, the extra factor is a product
of numbers $(1-p_i)/p_i\in[0,1]$, so the interval $[-D,1]$
is preserved. We may therefore assume $p_i<1/2$.

\section{An extremal problem for entire functions}\label{sec:lemmas}

Throughout the proof we use the principal square root. Put
\begin{equation*}
 E(z)=\exp\left(-\tfrac23\Re z^{3/2}\right),
\end{equation*}
where either limiting value may be used for $z$ on the negative real
axis. The following change of variable puts the dependence on $s$
in the interval on which a function is bounded.

\begin{lemma}\label{l:growth}
Let $D>0$. An even entire function $b$ is admissible in
\eqref{eq:profileD} if and only if $b(u)=f(s-u^2)$ for some real
entire function $f$ satisfying
\begin{equation}\label{e:growth}
 -D\le f(x)\le1\quad(x\le s),\qquad
 |f(z)|\ll_f E(z)\quad(|z|\to\infty).
\end{equation}
\end{lemma}

\begin{proof}
By evenness, $f(z)=b(\ii\sqrt{z-s})$ is entire. Put $M=\max(1,D)$.
Substitution in \eqref{e:class} for $b/M$ gives
\begin{equation*}
 \log |f(z)/M|\le
 -\tfrac23\Re(z-s)^{3/2}-s\Re\sqrt{z-s}
 =-\tfrac23\Re z^{3/2}+O_s(|z|^{-1/2}).
\end{equation*}
The expansion is uniform on the two sides of the cut.
Conversely, \eqref{e:growth} and the same expansion show that
\begin{equation*}
          \e^{\ii(2u^3/3-su)}f(s-u^2)/M
\end{equation*}
is bounded in the upper half plane. It has modulus at most one on
the real axis. Divide by $1-\ii\eps u$, apply the maximum principle
on half disks of increasing radii and let $\eps\to0^+$.
Reflection now gives \eqref{e:class} for $b/M$.
\end{proof}

\subsection{The point of transition}

We shall use the Airy function $A(z)=\Ai(z)$ and the estimates
\begin{equation}\label{e:Airybound}
 |A(z)|\ll |z|^{-1/4}E(z),\qquad
 |A'(z)|\ll |z|^{1/4}E(z)\qquad(|z|\ge1).
\end{equation}
These follow from the expansions of
Olver~\cite[Section~9.7(ii)]{Olver}, using the oscillatory expansions
near the negative real axis.

\begin{lemma}\label{l:threshold}
For $D>0$ the maximum in \eqref{eq:profileD} exists.
The function $\B_D$ is positive, continuous and nonincreasing.
There is a finite $s_D$ such that $\B_D(s)=1$ if and only if
$s\le s_D$. For $s\ge s_D$ the maximizer is unique.
\end{lemma}
\begin{proof}
The growth condition \eqref{e:class} gives a normal family for
$s$ in any bounded interval. Hence the maximum exists and is upper
semicontinuous in $s$. Monotonicity follows from the inclusion
$\cB_t\subseteq\cB_s$ for $t\ge s$. For right continuity take
a maximizer in the form $f(s-u^2)$ of Lemma~\ref{l:growth}.
On extending the real interval to $(-\infty,t]$ with $t>s$, division
by $\max_{s\le x\le t}\max(1,f(x),-f(x)/D)$ makes $f$ admissible.
This factor tends to one as $t\downarrow s$.

Take $f(z)=A(2^{-2/3}z)^2$ divided by its maximum on the real axis.
By \eqref{e:Airybound} and Lemma~\ref{l:growth} we get $\B_D(s)=1$
at a point where the maximum occurs. Positivity for all $s$
follows by monotonicity and $A(x)>0$ for $x\ge0$.
Substitution of $u=\ii\sqrt{s}$ into \eqref{e:class} with parameter
zero for a function $f$ as in \eqref{e:growth} gives
$\B_D(s)\le \max(1,D)\exp(-2s^{3/2}/3)$ for $s\ge0$.
This proves the assertion concerning $s_D$. For $D=1$ we have
$s_1=\crit<0$. In fact $b\in\cB_0$, $b(0)=1$ would imply
$b''(0)\le0$ and $b(\ii y)\ge1-O(y^4)$ as $y\to0$,
contradicting \eqref{e:class}.
For uniqueness we use the variable in \eqref{e:growth}. At $s=s_D$
every maximizer $f$ satisfies $f'(s)=0$. $f'(s)\geq0$ since
$f(s)=1$. If $f'(s)>0$, then for $t>s$ sufficiently close to $s$
the function $f/f(t)$ satisfies \eqref{e:growth} with $s$ replaced by
$t$, contrary to the definition of $s_D$.

Suppose that $f_1$ and $f_2$ are distinct maximizers, and that $f_1-f_2$
has a zero of order $j$ at $s$. Put
\begin{equation*}
 f=\tfrac12(f_1+f_2),\qquad g(z)=\frac{f_1(z)-f_2(z)}{(z-s)^j}.
\end{equation*}
Changing the order of the two functions if necessary, we may assume
$g(s)>0$. If $s>s_D$, consider $f+\eps g$. On a fixed sufficiently
small interval to the left of $s$ this function lies strictly between
$-D$ and one for small $\eps>0$, since $0<f(s)<1$. On the rest of $(-\infty,s]$
it is a convex combination of $f_1$ and $f_2$ if $\eps$ is small
enough. It satisfies the growth bound in \eqref{e:growth} and its
value at $s$ exceeds $\B_D(s)$, a contradiction. At $s=s_D$ we have
$j\geq2$. Use $f(z)+\eps(z-s)g(z)$ instead. It is at most one and
positive just to the left of $s$, and the same convexity argument
applies elsewhere. Its derivative at $s$ is positive, which we have
just excluded.
\end{proof}

One entire function determines $\B_D(s)$ for all $s\ge s_D$.

\begin{lemma}\label{lem:envelope}
There is a real entire function $H_D$ such that $\B_D(s)=H_D(s)$ for
$s\ge s_D$. It satisfies $H_D(s_D)=1$, $H_D'(s_D)=0$,
$H_D''(s_D)<0$ and decreases strictly to zero on $[s_D,\infty)$.
All its zeros are simple and real. Between consecutive zeros $H_D$ attains $1$ or $-D$ according to its sign.
\end{lemma}
\begin{proof}
Write $f_s$ for the unique maximizer in the variable of
\eqref{e:growth}, for $s>s_D$. Fix $s_0>s_D$.
There is an interval $I$ about $s_0$ such that
\begin{equation*}
              -D<f_s(x)<1\qquad(s,x\in I).
\end{equation*}
$f_s(s)=\B_D(s)$ is bounded away from one near $s_0$, and
the functions $f_s$ there have uniformly bounded derivatives on
compact intervals by \eqref{e:class} and Cauchy's estimate.

Take $s<t$ in $I$. Both $f_s$ and $f_t$ are admissible at both
points. If they differ, uniqueness gives $Q(s)<0<Q(t)$ for
$Q=f_t-f_s$. Choose $s<r<t$ with $Q(r)=0$. For small $\epsilon>0$,
\begin{equation*}
                  f_t(z)+\epsilon\frac{Q(z)}{z-r}
\end{equation*}
is entire and satisfies \eqref{e:growth} with $t$ in place of $s$.
In fact, on $x\le s$ it is a convex combination of $f_s(x),f_t(x)$,
and on $[s,t]$ we use the strict inequality above.
Its value at $t$ is greater than $\B_D(t)$, a contradiction.
Thus $s\mapsto f_s$ is constant on $(s_D,\infty)$.
Denote this common function by $H_D$. Continuity and
Lemma~\ref{l:threshold} give $H_D(s_D)=1$ and $H_D'(s_D)=0$.
Since $H_D$ is analytic, nonincreasing on $[s_D,\infty)$ and tends
to zero by \eqref{e:growth}, it is strictly decreasing there.

Fix $s_D<a<s$. If $H_D$ has a nonreal zero $\lambda$, consider
\begin{equation*}
 H_D(z)\left(1+\epsilon\frac{z-a}
                 {(z-\lambda)(z-\overline\lambda)}\right).
\end{equation*}
For small $\epsilon>0$ this decreases the modulus on $x<a$
and preserves the bound on $[a,s]$, while increasing the value at $s$.
This is impossible. The same argument excludes a multiple real zero,
using $-D<H_D<1$ in a small neighbourhood of that zero.
If $-D<H_D<1$ throughout a gap between consecutive zeros, use the two
endpoints in the denominator instead. On the closed gap the strict
inequality persists for small $\epsilon$, and off slightly enlarged
neighbourhoods of the gap the same comparison applies.
This proves the assertion concerning the critical values.

By \eqref{e:growth} the order of $H_D$ is at most $3/2$. It has
infinitely many zeros, since a polynomial times an exponential
of a linear function cannot have the prescribed decay at $+\infty$.
Hadamard factorization now gives
\begin{equation*}
 \left(\frac{H_D'}{H_D}\right)'(x)
                    =-\sum_{\lambda}\frac1{(x-\lambda)^2}<0
                 \qquad(H_D(x)\ne0),
\end{equation*}
where the sum is over the zeros of $H_D$. Taking $x=s_D$ proves
$H_D''(s_D)<0$.
\end{proof}

In particular $s_D$ is strictly increasing in $D$. If
$D'<D$ and $s_{D'}=s_D$, the maximizer for $D'$ would also be
a maximizer for $D$ there. By uniqueness the two entire functions
would coincide, which is impossible at a negative minimum between
two consecutive zeros. The same argument gives
$\B_{D'}(s)<\B_D(s)$ for $s>s_{D'}$. We write $H=H_1$.

\subsection{Bounds for the constant}\label{sec:constant}

Put $c_*=-\crit/3^{1/3}$. We show that
\begin{equation*}
                      \frac13<c_*<\frac23.
\end{equation*}
For the upper bound we move the largest maximum of the Airy
function a little to the right. Let $\lambda$ and $d$ denote the
largest zeros of $A$ and $A'$, respectively. By
Olver~\cite[Table~9.9.1]{Olver},
\begin{equation*}
 -2.34<\lambda<-2.33,\quad -1.02<d<-1,\quad
 0<A'(\lambda)<0.702,\quad A(d)>0.535 .
\end{equation*}
The entire function
\begin{equation*}
             Z(x)=A(x)+\frac{A'(x)}{8(x-d)}
\end{equation*}
satisfies the growth bound in \eqref{e:growth} by
\eqref{e:Airybound}. For $x\le\lambda$, Cauchy's inequality gives
\begin{equation*}
 |Z(x)|^2\le
 \left(A(x)^2-\frac{A'(x)^2}x\right)
 \left(1-\frac{x}{64(x-d)^2}\right)<0.466^2<Z(d)^2.
\end{equation*}
The first factor has derivative $A'(x)^2/x^2$ by
$A''(x)=xA(x)$, the second also increases, and $Z(d)=(1+d/8)A(d)$.

Writing $y=d+t(x-d)$, we have
\begin{equation*}
 Z'(x)=A'(x)+\frac18\int_0^1 t\{A(y)+yA'(y)\}\dd t .
\end{equation*}
On $[\lambda,d]$, $A\ge0$ and $A'$ decreases to zero. Thus
$Z'(x)\ge(1+\lambda/16)A'(x)\ge0$. On $[d,-0.96]$,
$|A''|\le1.02 A(d)$, whence $A(x)\ge0.998 A(d)$ and
\begin{equation*}
 Z'(x)\ge A'(x)+A(x)/16
       \ge(-1.02\cdot0.06+0.998/16)A(d)>0.
\end{equation*}
Thus $|Z|$ has its maximum at a point to the right of $-0.96$.
Normalizing there and using Lemma~\ref{l:growth} gives
$\crit>-0.96$, as required.

For the lower bound we compare with a product having two zeros
in the right half plane. Put
\begin{equation*}
 p(z)=\frac{73}{27}z-\frac29 z^3,\qquad
 G(z)=\e^{-p(z)}H\left(3^{1/3}\left(\frac{z^2}3-\frac{73}{27}\right)\right).
\end{equation*}
We have $|G|\le1$ for $\Re z\ge0$ by Lemma~\ref{l:growth}
and \eqref{e:class} with $u=\ii z/3^{1/3}$ and $s=-73\cdot3^{1/3}/27$.
Take $v=8/3$ and choose $1<b<v$ so that
\begin{equation*}
 B(z)=\frac{z-1}{z+1}\frac{z-b}{z+b},\qquad
                  g(x)=\e^{p(x)}B(x),\qquad g(v)=1.
\end{equation*}
Then $2.135<b<2.14$, $g(8/5)<-1$ and $g'(v)<0$.
$19.9<\e^{p(v)}<20.05$ and $\e^{p(8/5)}>30.3$
by the exponential series. For $x>b$,
\begin{equation*}
         \frac{g'(x)}{g(x)}
             =p'(x)+\frac{2}{x^2-1}+\frac{2b}{x^2-b^2}
\end{equation*}
is strictly decreasing and is negative at $v$ even with $b=2.14$.

Suppose that $\crit\ge-3^{1/3}/3$. Then the argument of $H$
in $G$ equals $\crit$ at some $x_0\ge v$. If $x_0>v$ then
$g(x_0)<1$. If $x_0=v$, use $H'(\crit)=0$ and $g'(v)<0$.
In either case $B-G$ is negative somewhere to the right of $v$.
For sufficiently small $\epsilon>0$ the function $(1+\epsilon)B-G$
therefore has successive signs $+,-,+,-$ at zero, at $8/5$,
just to the left of $v$ and at the above point to its right.
It has at least three positive zeros. But $|B|=1$ on the imaginary
axis and $B(z)\to1$ at infinity. Rouch\'e's theorem on a large
right half disk gives exactly two zeros, a contradiction.

\subsection{The decay of the maximum}\label{sec:tail}

A bound for the leading constant in the exponential decay follows
by concentrating at the extrema of a cosine. To attain the bound
we shall use a product of the Airy function and its derivative.
For $D\ne1$ a further term accounts for the midpoint of $[-D,1]$.

\begin{proposition}\label{prop:tail}
For every fixed $D>0$, as $s\to+\infty$,
\begin{equation*}
       \B_D(s)=\left(\frac{D+1}4+O_D(s^{-1/2})\right)
                      \e^{-2s^{3/2}/3}.
\end{equation*}
\end{proposition}
\begin{proof}
Put $a=(1-D)/2$, $b_0=(1+D)/2$, $\theta(z)=2z^3/3+z$,
$B(z)=H_D(-1-z^2)$ and $G(z)=\e^{\ii\theta(z)}B(z)$.
Applying Lemma~\ref{l:growth} with parameter $-1$ shows that
$|G|\le\max(1,D)$ in the upper half plane. We prove that for $y\ge1$
\begin{equation}\label{eq:PoissonG}
       |G(t+\ii y)|\le \frac{D+1}4+
                   C(D+1)\frac{y}{t^2+y^2}
\end{equation}
with an absolute $C$. Write
\begin{equation*}
 M(f)=\frac1\pi\int_\R f(v)\frac{y}{(v-t)^2+y^2}\dd v .
\end{equation*}
Then $M(G)=G(t+\ii y)$. For $j\ge2$, moving the line to height
$1/2$ gives
\begin{equation*}
 |M(B\e^{\ii j\theta})|=|M(G\e^{\ii(j-1)\theta})|
       \ll (D+1)\frac{y}{t^2+y^2}\e^{-j/3}.
\end{equation*}
$\Im\theta(v+\ii/2)=v^2+5/12$ and the kernel there
is $O((1+v^2)y/(t^2+y^2))$. The vertical sides tend to zero since
$\Im\theta(v+\ii w)\ge0$ for $0\le w\le1/2$.
Likewise $M(\e^{\ii j\theta})\ll y\e^{-j/3}/(t^2+y^2)$ for $j\ge1$.

Take $\psi=\theta-\arg G(t+\ii y)$, with arbitrary argument at zero.
On the real axis $(B-a)\cos^{2m+1}\psi\le b_0\cos^{2m}\psi$.
The largest coefficients in the exponential expansion of
$\cos^k\psi$ occur at $j=0$ for even $k$ and at $j=\pm1$ for
odd $k$. Applying $M$ and using the preceding estimates gives
\begin{equation*}
 \frac{2}{2^{2m+1}}\binom{2m+1}{m}|G(t+\ii y)|
 \le \frac{1}{2^{2m}}\binom{2m}{m}
    \left(b_0+O\left((D+1)\frac{y}{t^2+y^2}\right)\right)
\end{equation*}
uniformly in $m$. Letting $m\to\infty$ gives \eqref{eq:PoissonG}.
Take $t=0$, $y=\sqrt{s+1}$ and use
$2y^3/3-y=2s^{3/2}/3+O(s^{-1/2})$ for the upper bound.

For the reverse inequality put $b=2^{-2/3}$ and
$F(z)=-2\pi A(bz)A'(bz)$. By \eqref{e:Airybound},
$|F(z)|\ll E(z)$. For $x\to+\infty$, the expansions of
Olver~\cite[(9.7.5), (9.7.6), (9.7.9), (9.7.10)]{Olver} give
\begin{equation}\label{eq:product}
 F(x)=\left(\tfrac12+O(x^{-3/2})\right)\e^{-2x^{3/2}/3},
 \qquad F(-x)=\cos(2x^{3/2}/3)+O(x^{-3/2}).
\end{equation}
To impose the bound on the whole real axis while retaining the
first asymptotic, set
\begin{equation*}
 F_n(z)=F(z)-n\int_0^\infty \e^{-nu}F(z+u)\dd u
                         \qquad(n\ge1).
\end{equation*}
Since $E(z+u)\le E(z)$ for real $u\ge0$, the functions $F_n$
are entire and satisfy the same growth bound. For fixed $n$,
\begin{equation}\label{eq:retained}
       F_n(x)=\left(\tfrac12+O_n(x^{-1/2})\right)\e^{-2x^{3/2}/3},
\end{equation}
by $(x+u)^{3/2}\ge x^{3/2}+3u\sqrt x/2$.

We need some room in the bound on the negative real axis.
For $x\ge1$ write $\psi(u)=2(x-u)^{3/2}/3$ on $[0,x/2]$.
Multiplying the following integral by $n+\ii\sqrt x$ and
integrating by parts gives
\begin{equation*}
 n\int_0^{x/2}\e^{-nu+\ii\psi(u)}\dd u
 =\frac{n\e^{\ii\psi(0)}}{n+\ii\sqrt x}
                      +O\left(\e^{-nx/2}+\frac1{nx}\right).
\end{equation*}
Here $0\le\sqrt x+\psi'(u)\le u/\sqrt x$. The rest of the
exponential average of $F(-x+u)$ is $O(\e^{-nx/2})$. Hence
\eqref{eq:product} gives, uniformly for $n\ge1$,
\begin{equation*}
 |F_n(-x)|\le\sqrt{\frac{x}{x+n^2}}+O(x^{-3/2}+1/(nx)).
\end{equation*}
The first term is at most $1-1/(4x)$ for $x\ge1$.
Hence $|F_n(-x)|\le1-1/(8x)$ for all sufficiently large $x,n$.

Set $\beta=12^{-2/3}$ and
\begin{equation*}
 Q(z)=\frac{\int_0^\infty A(\beta(z+u))^{12}\dd u}
                 {\int_\R A(\beta u)^{12}\dd u}.
\end{equation*}
By \eqref{e:Airybound} the integrand in the numerator is
$\ll (1+|z+u|)^{-3}E(z+u)$ in modulus. Thus $Q$ is entire
with $|Q(z)|\ll E(z)$. On $\R$ we have $0\le Q\le1$,
$Q(-x)=1+O(x^{-2})$ and $Q(x)\ll x^{-2}E(x)$ for $x\ge1$.
It follows that
\begin{equation*}
               -D\le b_0 F_n(t)+a Q(t)\le1\qquad(t\in\R)
\end{equation*}
for large fixed $n$ depending on $D$. The preceding bound
for $F_n(-x)$ suffices on $t\le-M$ with $M$ large in terms of $D$.
On $[-M,\infty)$ use $F_n\to0$ uniformly by uniform continuity of
$F$ there and the fact that $aQ$ stays strictly inside $[-D,1]$.
Lemma~\ref{l:growth} and \eqref{eq:retained} give the matching
lower bound.
\end{proof}

\subsection{Dependence on the upper bound}

The condition $H_D'(s_D)=0$ enters in estimating $s_D$ for
large $D$. It accounts for the factor $s_D^{3/2}$ below.

\begin{theorem}\label{th:Dlimit}
The function $D\mapsto s_D$ is continuous and strictly increasing
on $(0,\infty)$, with range $(2^{2/3}\crit,\infty)$. As $D\downarrow0$,
\begin{equation*}
 H_D(z)\longrightarrow H(2^{-2/3}z)^2 .
\end{equation*}
As $D\to\infty$, writing $\tau=s_D$, we have
\begin{align}
 D&=(16+O(\tau^{-1/2}))\tau^{3/2}\e^{2\tau^{3/2}/3},\label{eq:Dcrit}\\
 H_D(\tau+z/\sqrt\tau)&=(1+z)\e^{-z}+O(\tau^{-3/2}).\label{eq:Dlocal}
\end{align}
Both assertions about entire functions are locally uniform in $z$.
\end{theorem}

For instance, if $s\to\infty$ and $D/(16s^{3/2}\e^{2s^{3/2}/3})\to c$
with $0<c\le1$, then $\B_D(s)\to c(1-\log c)$. In fact
\eqref{eq:Dcrit} gives $\sqrt{\tau}(s-\tau)\to-\log c$.
Now use \eqref{eq:Dlocal} and the fact that $\B_D(s)=1$
for $s\le\tau$.

\begin{proof}
By Lemmas~\ref{l:growth} and~\ref{lem:envelope}, with parameter
zero in the former,
\begin{equation}\label{eq:normalD}
           |H_D(z)|\le\max(1,D)E(z).
\end{equation}
For $0<d<D$ we have $(d/D)\B_D\le\B_d\le\B_D$ by scaling.
This gives right continuity of $s_D$. A jump on the left would
give a locally uniform subsequential limit of $H_d$ as $d\uparrow D$
equal to one throughout the gap, contrary to \eqref{eq:normalD}.
Strict increase was proved after Lemma~\ref{lem:envelope}.

The function $H(2^{-2/3}z)^2$ shows that $s_D\ge2^{2/3}\crit$.
Let $\tau_0$ be the limit at zero and $H_0$ any subsequential
limit of $H_D$. Then $H_0(\tau_0)=1$, $H_0\ge0$ on the real
axis, and all zeros are real by Hurwitz's theorem. Each has
even multiplicity by nonnegativity. Thus $H_0(2^{2/3}z)$ has
an entire square root real on the real line.
By \eqref{eq:normalD} its modulus is at most $E(z)$.
Taking the sign to give one at $2^{-2/3}\tau_0$ gives
$\tau_0\le2^{2/3}\crit$ and the square root is $H$ by uniqueness.

We next construct an admissible function attaining one at a given
large $s$. Fix $n$ sufficiently large in the preceding proof with
$D=1$, and set $U(x)=F_n(2^{-2/3}x)$. Then $|U|\le1$ on $\R$
and $|U(z)|\ll E(z)^{1/2}$. For $x\ge1$ that proof gives
\begin{align*}
 U(x)&=(1/2+O(x^{-1/2}))\e^{-x^{3/2}/3},\\
 U(-x)&=\Re\left(\frac{\ii\sqrt{x}}{2^{1/3}n+\ii\sqrt{x}}
                \e^{\ii x^{3/2}/3}\right)+O(x^{-1}).
\end{align*}
Put $r=\sqrt{s}$ and define
\begin{equation*}
      V(z)=\tfrac12\int_0^\infty\e^{-rt/2}U(z+t)\dd t .
\end{equation*}
Then $|V(z)|\ll r^{-1}E(z)^{1/2}$. Uniformly for $s-1/r\le x\le s$,
\begin{equation*}
 V(x)=\frac{1+O(1/r)}{4r}\e^{-x^{3/2}/3},\qquad
          2V'(x)=rV(x)-U(x)=(-r+O(1))V(x).
\end{equation*}
The first estimate follows by expanding $(x+t)^{3/2}$
through the linear term for $t\le1$, using convexity for the tail,
and the identity follows by integration by parts.

We also have
\begin{equation}\label{eq:Vosc}
             \sup_{x\le s}\sqrt{s-x}\,|V(x)|\le1+O(1/r).
\end{equation}
For $x\ge-r$ use $|V(x)|\le1/r$. For $x=-v$, $v>r$, use the
oscillatory estimate for $U$ up to $t=v/2$. Replacing the amplitude
by its value at $v$ costs $O(tv^{-3/2})$ in the integrand before
the exponential weight, and replacing the phase by
$v^{3/2}/3-t\sqrt v/2$ costs $O(t^2/\sqrt v)$. The resulting
integral has modulus at most $|r+\ii\sqrt v|^{-1}$ after extending
to infinity. The total error is
$O(1/(rv)+1/(r^3\sqrt v))$, proving \eqref{eq:Vosc}.

Choose $a=s-r^{-1}+C_0 r^{-2}$ with $C_0$ sufficiently large
and fixed. Then $f(z)=(z-a)V(z)^2$ is increasing on $[a,s]$ by
the derivative estimate. Its value at $s$ is
\begin{equation*}
         f(s)=\frac{1+O(1/r)}{16r^3}\e^{-2s^{3/2}/3}.
\end{equation*}
By \eqref{eq:Vosc}, $f/f(s)$ is admissible for
$D_s=(1+C/r)/f(s)$ with a sufficiently large fixed $C$.
The polynomial factor in the growth bound is absorbed by
increasing the power of $1-\ii\eps u$ in the proof of
Lemma~\ref{l:growth}. Hence $s_{D_s}\ge s$ and
$\tau=s_D\to\infty$ as $D\to\infty$.
Taking $s=\tau+1/\tau$ gives $s_{D_s}>s_D$, whence $D<D_s$.
Substituting the value of $f(s)$ gives the upper bound in
\eqref{eq:Dcrit}.

For the other bound let $Y=\sqrt{\tau+1}$ and take $G$ as in the
proof of Proposition~\ref{prop:tail}. On $\Re z\ge1/Y$ equation
\eqref{eq:PoissonG} gives
\begin{equation*}
 \left|\e^{-4C/(Yz)}G(\ii Yz)\right|\le (D+1)/4.
\end{equation*}
At $z=1$ the logarithmic derivative of this function is
$2Y^3-Y+4C/Y$ since $H_D'(\tau)=0$. Its derivative there has
modulus at most $(D+1)/(8(1-1/Y))$ by the Schwarz--Pick lemma
in this half plane. Substituting $G(\ii Y)=\exp(2Y^3/3-Y)$
gives the lower bound in \eqref{eq:Dcrit}.

Finally, for $D$ sufficiently large, put
$P(w)=\e^{2\tau^{3/2}w^3/3}H_D(\tau w^2)/D$.
By \eqref{eq:normalD}, $|P(w)|\le1$ on $\Re w>0$.
Also $P(1)\asymp\tau^{-3/2}$ and $P'(1)=2\tau^{3/2}P(1)$.
Taylor expansion with bounded second derivative gives
\begin{equation*}
 P\big((1+z/\tau^{3/2})^{1/2}\big)/P(1)=1+z+O(\tau^{-3/2})
\end{equation*}
on compact sets. Removing the exponential gives \eqref{eq:Dlocal}.
\end{proof}

For fixed $s$, the function $D\mapsto\B_D(s)$ is concave.
In fact, let $0<D_1<D_2$, $0<t<1$ and $D=tD_1+(1-t)D_2$.
For maximizers $f_i$ in the variable of \eqref{e:growth},
$tf_1+(1-t)f_2$ is admissible at $D$ by Lemma~\ref{l:growth}.
If $s>s_{D_1}$ the concavity inequality is strict. For $s<s_D$
this follows from $\B_D(s)=1$ and $f_1(s)<1$. For $s\ge s_D$
equality would identify the combination with $H_D$ by uniqueness.
Evaluating this identity at $s_D$ gives a contradiction, since
$f_1(s_D)=H_{D_1}(s_D)<1$ and $f_2(s_D)\le1$.

\subsection{A dual formula}

We use $\wh g(t)=\int_\R g(x)\e^{-\ii tx}\dd x$ and take
Fourier transforms of bounded functions in the sense of
distributions. The following criterion allows us to recognize
an element of $\cB_s$ from its restriction to the real axis.

\begin{lemma}\label{l:Fourier}
Let $b$ be a real even measurable function with $|b|\leq1$ almost
everywhere on $\R$. Then $b$ agrees almost everywhere with a function
in $\cB_s$ if and only if
\begin{equation}\label{e:support}
 \supp\wh{\,\e^{2\ii u^3/3}b(u)\,}\subseteq[s,\infty).
\end{equation}
\end{lemma}

\begin{proof}
Put $G(u)=\e^{\ii(2u^3/3-su)}b(u)$. If $b\in\cB_s$, then
$|G(u)|\leq1$ for $\Im u\geq0$. For
$h\in C_c^\infty((-\infty,0))$, move the line of integration in
$\int_\R G(u)\wh h(u)\dd u$ upwards. At height $y>0$ we have
$|\wh h(u)|\ll_{h,N}(1+|u|)^{-N}\e^{-\eta y}$ for some $\eta>0$.
This proves \eqref{e:support}.

Suppose conversely that $\supp\wh G\subseteq[0,\infty)$. Let $\chi$
be the Fourier transform of a smooth even probability density supported
in $(-1,1)$. The function
$G(u)\chi(\eps u)\e^{2\ii\eps u}$ is in $L^2(\R)$, has modulus
at most one and has Fourier transform supported in $[\eps,\infty)$.
Its Poisson integral is analytic in the upper half plane, as follows
from the multiplier $\e^{-y|\xi|}$ at height $y$. Its modulus is at
most one by positivity of the Poisson kernel. Letting $\eps\to0$
gives the same assertions for the Poisson integral of $G$, by
dominated convergence and normality. Its boundary values converge to
$G$ in $L^1$ on compact intervals.

Multiplying this integral by $\e^{-\ii(2u^3/3-su)}$ gives an analytic
function with real boundary values $b$. Reflect it by complex
conjugation across the real axis. The two functions are bounded
on bounded sets up to the axis, and their boundary values agree
in $L^1$ on compact intervals. Integration by parts above and below
the lines $\Im u=\pm\eps$ and passage to the limit therefore give
$\bar\partial b=0$ in the sense of distributions for the extension.
It has an entire representative, which is even by uniqueness. The
bound on the Poisson integral gives \eqref{e:class}.
\end{proof}

For real $g\in C^\infty_c(\R)$ put
\begin{equation*}
     (\test g)(u)=\frac2{\pi u}\Im\{\e^{2\ii u^3/3}\wh g(u)\}
             \quad(u>0),\qquad
     \IR_D(g)=\int_0^\infty\ell_D(-(\test g)(u))\dd u .
\end{equation*}
This integral is finite since $\wh g(0)$ is real.
The following lemma connects the point evaluation in the entire
function problem with the mean of the weights in the next section.

\begin{lemma}
If $b$ is admissible in \eqref{eq:profileD} and $g\in C_c^\infty((-\infty,s);\R)$, then
\begin{equation}\label{e:pairing}
 \int_0^\infty b(t)(\test g)(t)\dd t=b(0)\int_\R g.
\end{equation}
We have
\begin{equation}\label{eq:dual}
 \B_D(s)=\inf\{\IR_D(g):g\in C_c^\infty((-\infty,s);\R),\ \textstyle\int g=1\}.
\end{equation}
The infimum is unchanged on restricting to $g=h_1*h_2$, where
$h_1,h_2$ are real smooth functions of integral one, each compactly
supported in $(-\infty,s/2)$.
\end{lemma}
\begin{proof}
The function $G(t)=\e^{2\ii t^3/3}b(t)\wh g(t)$ is a Schwartz function since
the derivatives of $b$ on the real line have at most polynomial
growth by Cauchy's estimates on circles of radius $(1+|t|)^{-2}$.
Since the Fourier transform of $\wh g$ is $2\pi g(-\xi)$,
\eqref{e:support} gives $\supp\wh G\subseteq[s-\sup\supp g,\infty)$,
which is separated from zero. Fourier inversion gives
\begin{equation*}
 \pv\int_\R G(t)\frac{\dd t}t=\ii\pi G(0)
\end{equation*}
by the Dirichlet integral. The symmetrically truncated integrals
of $\e^{\ii t\xi}/t$ are bounded independently of the cutoffs and
$\xi$, so dominated convergence applies. Since $G(-t)=\overline{G(t)}$,
this proves \eqref{e:pairing}.

Write $d$ for the infimum. Then $d\ge\B_D(s)>0$. On the range of
$\test$ on these test functions the real linear functional
$\test g\mapsto d\int g$ is well defined and dominated by the
sublinear functional $V\mapsto\int_0^\infty\ell_D(-V(u))\dd u$.
For $\int g>0$ use the definition of $d$, and otherwise
use nonnegativity. Hahn--Banach gives an extension to $L^1$
dominated by the same functional. It is integration against a real
function taking values in $[-D,1]$. Extend the latter evenly to $\R$ and call it $b$.
Taking $g=h'$ gives
$(\test h')(t)=(2/\pi)\Re\{\e^{2\ii t^3/3}\wh h(t)\}$.
The integral of $h'$ is zero, so by symmetry
\begin{equation*}
 \int_\R b(t)\e^{2\ii t^3/3}\wh h(t)\dd t=0
 \qquad(h\in C_c^\infty((-\infty,s))).
\end{equation*}
For real $h$ the two half-lines give conjugate contributions.
Complex $h$ follow by linearity. Apply Lemma~\ref{l:Fourier} to $b/\max(1,D)$.
Then $b$ has an admissible representative, and \eqref{e:pairing}
gives $d=b(0)\le\B_D(s)$.
Finally, given $g$ of integral one, take $a<s/2$ with
$\sup\supp g-a<s/2$, put $h_1(x)=g(x+a)$, and approximate the point
mass at $a$ by smooth probability densities $h_2$ supported close to
$a$. Then $h_1*h_2\to g$ in the test function topology. The transforms
converge rapidly at infinity and in $C^1$ near zero, proving the last
assertion.
\end{proof}

\section{Perturbations preserving divisibility sums}\label{sec:reverse}

We first prove the part of Theorem~\ref{thm:finite} concerning the
examples and the corresponding lower bound for $E_D(L)$.

\subsection{An Airy integral}

We need to turn a function bounded on the real line into one with
prescribed support after a change of variable. For a related
support theorem for the Airy transform of integrable functions
see Lewis~\cite[Theorem~A.32]{Lewis}. Define $\U$ on the
Schwartz space $\Sch(\R)$ by
\begin{equation*}
             \wh{\U h}(\xi)=\e^{-\ii\xi^3/3}\wh h(\xi).
\end{equation*}
The operator $\U$ and its inverse preserve real functions and map
$\Sch(\R)$ onto itself.

\begin{lemma}\label{l:realize}
Let $b$ be admissible in \eqref{eq:profileD}. For any $\eta>0$ there
is a real $h\in\Sch(\R)$ supported in $[s-\eta,\infty)$ such that
$\phi=\U h$ satisfies
\begin{equation}\label{e:smooth}
 \phi(0)=b(0),\qquad -D<\phi(x)<1\quad(x>0).
\end{equation}
If $b(0)=1$, then $\phi'(0)<0$.
\end{lemma}
\begin{proof}
Let $\chi$ be the square of the Fourier transform of a smooth even
probability density supported in $(-1/2,1/2)$. Put
\begin{equation*}
 \phi(x)=b(\sqrt{x})\chi(\eta\sqrt{x}).
\end{equation*}
This defines an entire function. For real $t\ne0$ we have
$0\le\chi(t)<1$, and $\chi''(0)<0$. Thus \eqref{e:smooth} holds.
If $b(0)=1$, then $2\phi'(0)=b''(0)+\eta^2\chi''(0)<0$.
For every $N>0$, integration by parts in $\chi$ and \eqref{e:class}
give
\begin{equation}\label{e:phidecay}
 |\phi(-z)|\ll_{D,\eta,N}(1+|z|)^{-N}
 \exp\left(-\tfrac23\Re z^{3/2}-(s-\eta)\Re\sqrt z\right).
\end{equation}
By evenness we have
$\phi(-z)=b(\ii\sqrt z)\chi(\ii\eta\sqrt z)$, independently
of the choice of square root of $-z$.
Cauchy's estimates on circles of radius $(1+|x|)^{-1}$ about real
$x$ show that $\phi\in\Sch(\R)$.

Set $h=\U^{-1}\phi$. By the Fourier integral for $A$ in
Olver~\cite[(9.5.1)]{Olver} we have
\begin{equation*}
 h(t)=\int_\R A(z+t)\phi(-z)\dd z.
\end{equation*}
Here $\wh A(\xi)=\e^{\ii\xi^3/3}$ in the sense of distributions.
To see this directly, truncate the inverse Fourier integral at
$|\xi|\leq T$. The integrals converge uniformly on compact intervals
by integration by parts, and converge as distributions by Fourier
inversion.

Let $\omega=\e^{2\pi\ii/3}$. By the connection formula of
Olver~\cite[(9.2.12)]{Olver},
\begin{equation*}
 A(w)=-\omega A(\omega w)-\omega^2 A(\omega^2 w).
\end{equation*}
For $\Im z\geq0$ and $z\neq-t$ we have
$-2\pi/3\leq\arg(\omega^2(z+t))\leq\pi/3$ and
$(\omega^2(z+t))^{3/2}=-(z+t)^{3/2}$, taking the upper limiting value
on the cut. By \eqref{e:Airybound} and \eqref{e:phidecay}, the product
$A(\omega^2(z+t))\phi(-z)$ on a large upper semicircle is
\begin{equation*}
 \ll_{D,\eta,N,t}(1+|z|)^{-N}
 \exp\left((t-s+\eta)\Re\sqrt z+O_t(|z|^{-1/2})\right).
\end{equation*}
We used $(z+t)^{3/2}=z^{3/2}+\tfrac32t\sqrt z+O_t(|z|^{-1/2})$.
For $t<s-\eta$ the integral on the semicircle tends to zero.
The corresponding bound for $A(\omega(z+t))\phi(-z)$ follows by
conjugation in the lower half plane. Both integrals on the real axis
therefore vanish by Cauchy's theorem. This proves the required
support condition.
\end{proof}

\subsection{Removing the selected factors}

We suppose $p_i<1/2$ and write $a_i=1-p_i$, $\delta_i=1-2p_i$
and $x_i=t_i/r$. Fix $s'>s$ and take in Lemma~\ref{l:realize}
a maximizer for $\B_D(s')$ and $0<\eta<s'-s$. Thus
\begin{equation*}
                G(y)=h((y-2m)/r)
\end{equation*}
vanishes for $y\le L$ when $r$ is large. For
$\tau_tG(y)=G(y+t)$ form the commuting operators
\begin{equation}\label{eq:allpass}
 U_i=\frac{a_i+p_i\tau_{t_i}}{a_i+p_i\tau_{-t_i}},\qquad
 C(T)=\left(\prod_{i\notin T} U_i\right)G(t_T),\qquad
 Z(T)=(-1)^{|T|}C(T).
\end{equation}
The inverses are defined by convergent geometric series.
The product in \eqref{eq:allpass} is over the \emph{unselected}
coordinates. In this way every factor has a Fourier multiplier of
modulus one, even when the probabilities do not tend to zero.

For $J\subseteq I$ we have
\begin{align}
 \sum_{T\supseteq J}\sigma(T) Z(T)
 &=(-1)^{|J|}\prod_{i\in J}p_i
       \left(\prod_{i\notin J}(a_i U_i-p_i\tau_{t_i})\right)G(t_J)
     \notag\\
 &=(-1)^{|J|}\prod_{i\in J}p_i
       \left(\prod_{i\notin J}\frac{\delta_i}{a_i+p_i\tau_{-t_i}}\right)G(t_J).
 \label{eq:cancel}
\end{align}
Only arguments at most $t_J$ occur in the last expression, so it is
zero for $t_J\le L$.

Put
\begin{equation*}
 \rho_T=\sum_{i\in T}\delta_i x_i,\qquad
 \lambda_T=\sum_{i\in T}p_i a_i\delta_i x_i^3,\qquad
 \phi_\alpha(y)=\frac1{2\pi}\int_\R
             \e^{\ii y\xi-\ii\alpha\xi^3/3}\wh h(\xi)\dd\xi.
\end{equation*}
In particular $\lambda_I=1$, $\phi_1=\phi$ and
$\lambda_T\le\rho_T/(4r^2)$. We claim that uniformly in $T$,
\begin{equation}\label{eq:uniform}
                   C(T)=\phi_{1-\lambda_T}(\rho_T)+o(1).
\end{equation}
For $a=1-p$, $0\le p\le1/2$ and $|w|\le1$,
\begin{equation}\label{eq:arg}
 \arg(a+p\e^{\ii w})
  =pw-\tfrac16pa(1-2p)w^3+O\big(pa(1-2p)|w|^5\big).
\end{equation}
The remainder has the stated factor since the argument is smooth
in $(p,w)$ and is linear in $w$ at $p=0$ and at $p=1/2$.
For $|\xi|\le r$, substituting $w=\xi x_i$ and adding twice these
arguments over $i\notin T$ gives, after the translation by $t_T-2m$,
\begin{equation*}
 \rho_T\xi-\tfrac13(1-\lambda_T)\xi^3+O(|\xi|^5/r^2).
\end{equation*}
This proves \eqref{eq:uniform} by Fourier inversion. In particular
the error is $O_h(r^{-2})$. The functions $\phi_\alpha$ decrease
rapidly at infinity uniformly for $0\le\alpha\le1$, by integration
by parts. On bounded intervals of $\rho_T$ we have $\lambda_T=o(1)$.
Consequently
\begin{equation}\label{eq:capC}
 C(\varnothing)=\B_D(s')+o(1),\qquad
          -D-o(1)\le C(T)\le1+o(1)\quad(T\subseteq I).
\end{equation}

For $P$ as in \eqref{eq:loss}, orthogonality gives
\begin{equation*}
 C(\varnothing)=-\sum_{T\ne\varnothing}\nu(T)(-1)^{|T|}P(T) C(T).
\end{equation*}
By \eqref{eq:capC} this is at most $1+o(1)$ times the objective in
\eqref{eq:loss}. Thus $\liminf E_D(L)\ge\B_D(s')$. When $D=1$, put
$c=1\pm Z/\max(1,\max_T|Z(T)|)$. These two functions take values
in $[0,2]$, satisfy \eqref{eq:fixed} and give empty masses
$1\pm\B(s')+o(1)$. Formula~\eqref{eq:heavy} extends both arguments
to all $p_i$. Letting $s'\downarrow s$ gives the required bounds
by continuity.

\subsection{An exact zero}

For $s<s'<s_D$ we shall show that $C(T)/C(\varnothing)$
belongs to $[-D,1]$ for every $T$ once $r$ is sufficiently
large. The error in \eqref{eq:uniform} alone does not suffice,
since $\rho_T$ may be arbitrarily small.
We prove that along any sequence with $0<\rho_T\to0$,
\begin{equation}\label{eq:smallrho}
 \frac{C(T)-C(\varnothing)}{\rho_T}\longrightarrow\phi'(0)<0.
\end{equation}
This will also give a strict margin at nonempty sets in the
application to the integers.

For $\Im z\le0$ define
\begin{equation*}
 A_i(z)=\frac{p_i+a_i\e^{-\ii x_i z}}{a_i+p_i\e^{-\ii x_i z}},
 \qquad H_i(z)=\e^{\ii\delta_i x_i z}A_i(z).
\end{equation*}
For $w=\e^{-\ii x_i z}$ the difference
$|a_i+p_i w|^2-|p_i+a_i w|^2=\delta_i(1-|w|^2)$
is nonnegative. Thus $|A_i|\le1$. The multiplier for $C(T)$ in
\eqref{eq:allpass}, acting on $\wh h$, is
$\e^{\ii\rho_T z}\prod_{i\notin T}H_i(z)$.
The quotient in \eqref{eq:smallrho} is therefore the integral of
\begin{equation}\label{eq:quotient}
 \frac{\wh h(z)}{2\pi}\e^{\ii\rho_T z}
   \left(\prod_{i\notin T}H_i(z)\right)
       \frac{1-\prod_{i\in T}A_i(z)}{\rho_T}
\end{equation}
over the real axis. We move to the curve $z=u-\ii/(1+u^2)$
to avoid the small denominators that can occur as $p_i\to1/2$.

Here are the estimates for this displacement. Write $z=u-\ii v$
with $0\le v\le(1+u^2)^{-1}$. We have
\begin{equation}\label{eq:contour}
     |H_i(z)|\le \exp\big(Cv(1+u^2)p_i a_i\delta_i x_i^3\big).
\end{equation}
If $(1+|u|)x_i\le1$, use \eqref{eq:arg} in its analytic form.
$\log H_i$ vanishes to order three at zero and its derivative
is $O(p_i a_i\delta_i x_i^3|z|^2)$ in this disk, by the same
Taylor expansion. Integrate from $u$ to $u-\ii v$.
Otherwise $(1+u^2)x_i^2\ge1/2$. If $p_i\ge1/4$, use
$p_i a_i\ge3/16$ and $|H_i|\le\exp(\delta_i x_i v)$.
If $p_i<1/4$, write
\begin{equation*}
 H_i(z)=\e^{-2\ii p_i x_i z}
                  \frac{a_i+p_i\e^{\ii x_i z}}{a_i+p_i\e^{-\ii x_i z}} .
\end{equation*}
Its logarithmic derivative is $O(p_i x_i)$ on this segment
since $x_i\le1/r$. This proves \eqref{eq:contour} in all cases.
As $\lambda_I=1$, the product in \eqref{eq:quotient} is bounded.
Also $\wh h$ is analytic below the axis, continuous up to it and
rapidly decreasing uniformly in the strip under consideration.
This follows by integration by parts since $h$ is supported on
a half-line. Thus the displacement is justified for each finite $I$.

On the lower curve the identity
\begin{equation*}
 1-A_i(z)=\delta_i\frac{1-\e^{-\ii x_i z}}{a_i+p_i\e^{-\ii x_i z}}
\end{equation*}
gives $|1-A_i(z)|\ll\delta_i x_i(1+|u|)^4$.
For $(1+|u|)x_i\le1$ the denominator is bounded below by
a constant, and otherwise it is at least
$(1-\e^{-x_i v})/2\gg v x_i$.
Telescoping and $|A_i|\le1$ give a polynomial bound for the
last quotient in \eqref{eq:quotient}, independent of $T$.
For fixed $z$ that quotient tends to $\ii z$ by
$\log A_i(z)=-\ii\delta_i x_i z+O_z(p_i a_i\delta_i x_i^3)$
and $\lambda_T\le\rho_T/(4r^2)$. The other multiplier tends to
$\e^{-\ii z^3/3}$ by \eqref{eq:arg}. Dominated convergence and
returning to the real axis now give \eqref{eq:smallrho}.
For the return displacement use
$|\e^{-\ii z^3/3}|=\exp(-u^2v+v^3/3)$.

There is a constant $c>0$ such that for all sufficiently large $r$,
\begin{equation}\label{eq:strict}
 -D+c\le C(T)\le C(\varnothing)-c\min(1,\rho_T)
                        \qquad(T\ne\varnothing).
\end{equation}
Near zero use \eqref{eq:smallrho} and $C(\varnothing)\to1$.
On compact subintervals of $(0,\infty)$ use \eqref{eq:uniform}
and the strict inequalities in \eqref{e:smooth}. For $\rho_T$
tending to infinity use the uniform decay following
\eqref{eq:uniform}. Thus division by $C(\varnothing)$ gives
the required bounds. After the sign $(-1)^{|T|}$ is removed,
the extension in \eqref{eq:heavy} multiplies these values by
numbers in $[0,1]$. The orthogonality identity above now gives
$E_D(L)\ge1$. For $D=1$ take $c(T)=1\pm Z(T)/C(\varnothing)$
to attain both endpoints of $[0,2]$ under the additional
constraint $0\le c\le2$.

\section{Products of two weights}\label{sec:upper}

We prove the remaining inequalities of Theorem~\ref{thm:finite}.
As before we may take $p_i<1/2$. For a random subset $B$ with
law $\sigma$, write
\begin{equation*}
 Y=\frac{t_B-m}{r},\qquad v_i=p_i a_i x_i^2,\qquad
 v=\Var Y=\sum_i v_i,\qquad d_v=(2\pi v)^{-1/2}.
\end{equation*}
Recall that $x_i=t_i/r$, $a_i=1-p_i$ and $\delta_i=1-2p_i$.
Thus $\sum_i v_i\delta_i x_i=1$ and $v\ge r$.

\subsection{An isometry}

For a bounded function $J$ define
\begin{equation*}
 \Q_J(T)=\sum_{U\subseteq T}(-1)^{|U|}\E[J(Y)\mid U\subseteq B].
\end{equation*}
In particular $\Q_J$ has level at most $m+\sigma_0 r$ if
$J$ vanishes above $\sigma_0$. Put $Y_i=Y-x_i\ind_{i\in B}$.
Then
\begin{equation}\label{eq:finiteiso}
 \mass{|\Q_J|^2}=\E |J(Y)|^2,\qquad
 \mass{\ind_{i\in T}|\Q_J|^2}
       =p_i a_i\,\E|J(Y_i)-J(Y_i+x_i)|^2 .
\end{equation}
The two values $(u,w)$ in one coordinate are transformed
to $(a_i u+p_i w,a_i(u-w))$, whose squared norm with masses
$1,p_i/a_i$ is $a_i|u|^2+p_i|w|^2$. Taking products gives the
first identity, and retaining the second output in coordinate $i$
gives the second.

We shall use
\begin{equation}\label{eq:smooth}
 Y/\sqrt v\ \Longrightarrow\ \mathcal N(0,1),\qquad
                \E J(Y)=d_v\int J+o(d_v)
\end{equation}
for smooth $J$ supported in a fixed compact interval with bounded
derivatives of each order. The second assertion also holds for
$Y_i+w$ uniformly in $i$ and $|w|\le1$.
To see this, write $\varphi(u)=\E\e^{\ii uY}$.
Expansion of the independent factors gives
$\varphi(u/\sqrt v)\to\e^{-u^2/2}$ for each fixed $u$.
Also
\begin{equation*}
 |\varphi(u)|\le\exp\left(-\tfrac12\sum_i
                         4p_i a_i\sin^2(ux_i/2)\right)
            \le \e^{-vu^2/4}\quad(|u|\le r).
\end{equation*}
On any interval of length $r$, take a point $u_0$ where
$|\varphi|$ is largest. By the first bound and the triangle
inequality for the chords $|1-\e^{\ii ux_i}|$,
$|\varphi(u)|^2\le|\varphi(u)\varphi(u_0)|
 \le\e^{-v(u-u_0)^2/8}$ there.
Hence the integral of $|\varphi|$ on any such interval is $O(d_v)$.
Fourier inversion proves \eqref{eq:smooth}, using rapid decrease
outside $[-r,r]$. Omitting one factor replaces $v$ by
$v-v_i\sim v$ and shifts the mean by at most $1/r$.

\subsection{The unsigned and signed objectives}

Take real smooth functions $h_1,h_2$ of integral one, each compactly
supported in $(-\infty,s/2)$. The estimates here are uniform if the
supports lie in a fixed compact subinterval and the derivatives of
each order are uniformly bounded. We shall make a small change in
the two functions below. Put
\begin{equation}\label{eq:productP}
 I_j(x)=\int_x^\infty h_j(y)\dd y,\qquad
 P=\tfrac12(\Q_{h_1}\Q_{I_2}+\Q_{h_2}\Q_{I_1}).
\end{equation}
All products of two of these transforms have level at most $L-1$
for large $r$. The difference $I_j(x)-\ind_{x\le0}$ is bounded
and supported on a fixed compact interval. The central limit
theorem therefore gives $\Q_{I_j}(\varnothing)=1/2+o(1)$.
Together with \eqref{eq:smooth} this gives
\begin{equation}\label{eq:mixempty}
          P(\varnothing)\sim d_v/2 .
\end{equation}
For $J=h_1,h_2,I_1,I_2$, integration of $J'$ over a segment of
length $x_i$ in \eqref{eq:finiteiso}, followed by Cauchy's
inequality and \eqref{eq:smooth}, gives
\begin{equation}\label{eq:mixenergy}
       \mass{\ind_{i\in T}\Q_J^2}\ll v_i d_v .
\end{equation}

We want $P$ to be small off the empty set in the sense that
\begin{equation*}
 A_D(P)=\sum_{T\ne\varnothing}\nu(T)\ell_D((-1)^{|T|}P(T))
\end{equation*}
is small. For the ordinary sieve the following lemma explains
why $A_1(P)$ occurs even though the weights must have a prescribed
sign on every nonempty set.

\begin{lemma}\label{lem:repair}
For $\iota=\pm1$ there exists a polynomial $W_\iota$ of level at
most $L$ such that
\begin{equation*}
 W_\iota\le\iota P(\varnothing)e_0,\qquad
 \mass{W_\iota}\ge\iota P(\varnothing)-(1+o(1))A_1(P)-o(d_v).
\end{equation*}
\end{lemma}
\begin{proof}
Write $v_T=\sum_{i\in T}v_i$ and recall
$\rho_T=\sum_{i\in T}\delta_i x_i$. Put
\begin{equation*}
 R(T)=\frac14\left(v^{-1/4}\rho_T+\frac{2v_T}{v}\right)
       \sum_{j=1}^2(\Q_{h_j}^2+\Q_{I_j}^2)(T),\qquad Z=\iota P-R .
\end{equation*}
The linear factor has level at most one. By \eqref{eq:mixenergy}
and $\sum_i v_i\delta_i x_i=1$,
$\mass R\ll d_v(v^{-1/4}+\max_i v_i)=o(d_v)$.
The sum of squares is at least $4|P|$.
Thus $Z(U)>0$ requires $\rho_U<v^{1/4}$ and $v_U<v/2$.

For such a $U$ use \eqref{eq:finiteiso} on the remaining
coordinates with the indicator of the event
$t_{B\setminus U}\le (L-t_U)/2$. Its probability is
\begin{equation*}
 q_U=\Prob\left\{\frac{t_{B\setminus U}-\E t_{B\setminus U}}
                   {r\sqrt{v-v_U}}
              \le\frac{s-\rho_U+o(1)}{2\sqrt{v-v_U}}\right\}
        =1/2+o(1)
\end{equation*}
uniformly. The standardized third absolute moments sum to at
most $1/(r\sqrt{v-v_U})$, since each centered summand before
normalization is bounded by one. Thus the Berry--Esseen error
is $o(1)$, and the displayed threshold is $O(v^{-1/4})+o(1)$.
The transform divided by $q_U$, denoted by $Y_U$, has value one
at the empty set and squared norm $1/q_U$. Put
\begin{equation*}
 W_\iota(T)=Z(T)-
    \sum_{\substack{\varnothing\ne U\subseteq T\\Z(U)>0}}
                   Z(U)Y_U(T\setminus U)^2 .
\end{equation*}
Each summand has level at most $t_U+(L-t_U)=L$.
The term $U=T$ enforces the sign when needed.
By factorization over disjoint sets the integral subtracted is
$\sum_{U\ne\varnothing,\ Z(U)>0}\nu(U) Z(U)/q_U$.
It is at most $(2+o(1))\sum_{U\ne\varnothing}
\nu(U)(\iota P(U))_+$. Now use $x-2x_+=-|x|$.
\end{proof}

\subsection{The product of the moduli}

To control the double integral for $P$ we first give an estimate
valid at all frequencies. For $u>0$ put
\begin{equation*}
 A_u=\Q_{\exp(\ii uY)},\qquad B_u=|A_u|,\qquad
 d_i(u)=2\sqrt{p_i a_i}|\sin(ux_i/2)|,\qquad
 e_i(u)=\sqrt{1-d_i(u)^2}.
\end{equation*}
Here $\Q_{\exp(\ii uY)}$ denotes the transform for $J(y)=\e^{\ii uy}$.
On multiplying $B_u(T)$ by $\sqrt{\nu(T)}$, coordinate $i$
contributes $e_i(u)$ if absent and $d_i(u)$ if present.
Thus
\begin{equation}\label{eq:foverlap}
 \nu(T) B_u(T)B_w(T)=K(u,w)\Pi_{u,w}(T),\qquad
 K(u,w)=\prod_i k_i,\qquad k_i=e_i(u)e_i(w)+d_i(u)d_i(w),
\end{equation}
where $\Pi_{u,w}$ is the product law with probabilities
$d_i(u)d_i(w)/k_i$. In particular
\begin{equation}\label{eq:fK}
 K(u,w)\le\exp\left(-\tfrac12
                         \sum_i(d_i(u)-d_i(w))^2\right).
\end{equation}

If $v$ were bounded by a fixed power of $r$, the rapid decrease
of the test functions would suffice to truncate the integrals
at $r$. For general $v$ we average each test function over short
intervals. Let $\chi$ be the Fourier transform of the mixture of
uniform measures on $[-x_i,x_i]$ with probabilities $\alpha_i=v_i/v$,
so that
\begin{equation*}
 \chi(u)=\sum_i\alpha_i\frac{\sin(ux_i)}{ux_i},\qquad
 N(u)=\left(\sum_i d_i(u)^2\right)^{1/2},\qquad
 |\chi(u)|\le\min\left(1,\frac{N(u)}{u\sqrt v}\right).
\end{equation*}
The last bound follows from $|\sin(2t)|\le2|\sin t|$ and Cauchy's
inequality. Notice that $N(u)\le\sqrt v\,u$.

\begin{lemma}\label{lem:overlap}
For every fixed $a>0$ and every $w\ge0$ we have
\begin{equation*}
         \int_0^M|\chi(u)|^2 K(u,w)^a\dd u
                     \ll_a (1+M/r)/\sqrt v \qquad(M\ge1).
\end{equation*}
\end{lemma}
\begin{proof}
Write $g_i(u)=2|\sin(ux_i/2)|/x_i$, $c_i=|\cos(ux_i/2)|$,
$C=\sum_i\alpha_i c_i$ and $\Delta_i=g_i(u)-g_i(w)$.
Thus $|g_i'|=c_i$ almost everywhere, $|\chi|\le C$, and the sum
in \eqref{eq:fK} is $v\sum_i\alpha_i\Delta_i^2$.
When $C>0$, Jensen's inequality with weights $\alpha_i c_i/C$
gives
\begin{equation*}
 |\chi|^2 K^a
 \le C\sum_i\alpha_i c_i\exp(-av C\Delta_i^2/2)
 \ll_a \sum_i\frac{\alpha_i c_i}{1+v\Delta_i^2}.
\end{equation*}
In the first inequality use $c_i\le1$ before applying Jensen.
The same bound holds for $C=0$. On each interval of monotonicity
of $g_i$ the substitution $t=\sqrt v\,\Delta_i$ bounds the
integral of the $i$th term by $\pi\alpha_i/\sqrt v$.
There are $O(1+M/r)$ such intervals for each $i$.
\end{proof}

From now on in \eqref{eq:productP} replace $h_j$ by the function
$h_j^*$ with Fourier transform $\chi^3\wh h_j$ and replace
$I_j$ accordingly. This enlarges each support by at most $3/r$
on either side and preserves all the estimates above.
For $T\ne\varnothing$ we have
\begin{align}
 \Q_{h_j^*}(T)&=\frac1\pi\int_0^\infty
       \Re\{A_u(T)\wh h_j^*(u)\}\dd u,\notag\\
 \Q_{I_j^*}(T)&=\frac1\pi\int_0^\infty
       \Re\{\ii A_w(T)\wh h_j^*(w)\}\frac{\dd w}w .
 \label{eq:twoft}
\end{align}
For the second identity integrate the formula for the derivative
from zero. The constant has zero transform on nonempty sets.

We claim that in the integral of either product of
\eqref{eq:twoft} over nonempty sets the part $\max(u,w)>r$ costs
$o(d_v)$, even with absolute values inside the integrals.
Let
\begin{equation*}
 K_+(u,w)=K(u,w)\Pi_{u,w}(T\ne\varnothing)
                 \le\min\{K(u,w),N(u)N(w)\}.
\end{equation*}
The second bound follows by distinguishing a present coordinate
in \eqref{eq:foverlap}, using $k_i\le1$, and summing.
On $w\ge1$ we can drop $1/w$ and apply Lemma~\ref{lem:overlap}
in $u$, using rapid decrease of $\wh h_j$ and summing over
dyadic intervals. For $0<w<1$ and $u>r$ put
$z=\sqrt v\, w$ and $b=|N(u)-N(w)|$. We have
\begin{equation*}
 K\le\e^{-b^2/2},\qquad
 \frac{|\chi(u)|}{w}\le\frac{b+z}{uz},\qquad N(u)N(w)\le(b+z)z .
\end{equation*}
For $z\ge1$ use $K_+\le K$, and for $z<1$ use
$K_+\le\sqrt{K(b+z)z}$. In both cases
\begin{equation*}
          K_+\,|\chi(u)|/w\ll K^{1/4}(1+w^{-1/2}).
\end{equation*}
The other two factors of $\chi(u)$ allow another application of
Lemma~\ref{lem:overlap}. This proves the claim.

\subsection{Frequencies near the diagonal}

We can now identify the limiting objective in \eqref{eq:loss}.
The use of an antiderivative and the sum of two products in
\eqref{eq:productP} will cancel the terms with opposite phases
before the sign of the integrand is taken.

\begin{lemma}\label{lem:mixed}
For $P$ with the preceding choice of $h_j^*$,
\begin{equation*}
                   \limsup_{r\to\infty}\frac{A_D(P)}{d_v}
                            \le\frac12\IR_D(h_1*h_2).
\end{equation*}
\end{lemma}
\begin{proof}
For $0<u,w\le r$ let
\begin{equation*}
 \theta_i(u)=\arcsin d_i(u),\qquad
 \psi(u)=\arg\varphi(u),\qquad
 \gamma_i(u)=ux_i/2-\arg(a_i+p_i\e^{\ii ux_i}),
\end{equation*}
with continuous arguments starting at zero. Then
\begin{equation}\label{eq:phase}
 \begin{aligned}
  &k_i=\cos(\theta_i(u)-\theta_i(w)),\qquad
                   K\le\e^{-v(u-w)^2/4},\\
  &A_u(T)=(-\ii)^{|T|}B_u(T)
         \exp\left(\ii\psi(u)+\ii\sum_{i\in T}\gamma_i(u)\right),\\
  &\psi(u)=-u^3/6+O(u^5/r^2),\qquad
    \gamma_i(u)=\delta_i ux_i/2+O(\delta_i u^3 x_i^3).
 \end{aligned}
\end{equation}
$d_i'(u)\ge\sqrt{v_i}\cos(1/2)$, which gives the first
line by \eqref{eq:fK}. The present coordinate has phase
$\arg(1-\e^{\ii ux_i})=ux_i/2-\pi/2$ before centering.
The last line follows from \eqref{eq:arg}.
Since $k_i\ge\cos(1/2)$, under $\Pi_{u,w}$ we have
\begin{equation*}
           \E |T|\ll vuw,\qquad \E\rho_T\ll uw .
\end{equation*}

Put $n=|T|$,
$Z_j(u)=(-\ii)^n\exp(\ii\psi(u)+\ii\sum_{i\in T}\gamma_i(u))
          \wh h_j^*(u)$ and
\begin{equation*}
 R(u,w)=\frac{\Re Z_1(u)\Re(\ii Z_2(w))+
                    \Re Z_2(u)\Re(\ii Z_1(w))}{2w}.
\end{equation*}
Subadditivity and positive homogeneity of $\ell_D$,
\eqref{eq:twoft} and the truncation just proved give
\begin{equation}\label{eq:double}
 A_D(P)\le\frac1{\pi^2}\int_0^r\!\int_0^r
 K(u,w)\E_{\Pi_{u,w}}\big[\ind_{n\ge1}\ell_D((-1)^n R(u,w))\big]
                       \dd u\dd w+o(d_v).
\end{equation}
Let $t=(u+w)/2$, $y=\sqrt v(u-w)$, so
$\dd u\dd w=\dd t\dd y/\sqrt v$. For fixed $t>0$, $y\in\R$,
\begin{equation*}
 K(u,w)\to\e^{-y^2/2},\qquad
 \E_{\Pi_{u,w}}\rho_T\to t^2,\qquad
                \Var_{\Pi_{u,w}}\rho_T\ll_t 1/r .
\end{equation*}
For the first limit use $\theta_i'(\xi)=\sqrt{v_i}(1+O_t(r^{-2}))$
between $u$ and $w$, and expand $\log\cos$. The probabilities in
\eqref{eq:foverlap} equal $(t^2+o(1))v_i$ uniformly. This proves
the last two estimates since $\sum v_i\delta_i x_i=1$ and
$\delta_i x_i\le 1/r$. Also $\Pi_{u,w}(n=0)\to0$.

The phase $\psi(u)+\sum_{i\in T}\gamma_i(u)$ therefore tends in
probability to $-t^3/6+t^3/2=t^3/3$, as does the phase at $w$.
Now $\chi(u)\to1$ and
$\Re z\Re(\ii w)+\Re w\Re(\ii z)=-\Im(zw)$.
Keeping the common factor $(-\ii)^n$ in the two $Z_j$, we obtain
in mean
\begin{equation*}
      (-1)^n R(u,w)\longrightarrow
            -\frac1{2t}\Im\{\e^{2\ii t^3/3}\wh h_1(t)\wh h_2(t)\}.
\end{equation*}

For completeness we justify passage to the limit in
\eqref{eq:double}. When $t\ge1/2$ and $w\ge u/2$, use
$1/w\le3/(2t)$, rapid decrease and \eqref{eq:phase} to obtain an
integrable majorant in $t,y$. For $t<1/2$ the reality of
$\wh h_j^*(0)$ and \eqref{eq:phase} give
\begin{equation*}
 |R(u,w)|\ll
 \begin{cases}
        1+\rho_T & (n\ \text{even}),\\
        (u/w)(1+\rho_T)& (n\ \text{odd}).
 \end{cases}
\end{equation*}
The constant term vanishes in $\Re(\ii Z_j(w))$ for
even $n$ and in $\Re Z_j(u)$ for odd $n$. This suffices when
$w\ge u/2$. When $w<u/2$ we have $K\le\e^{-vu^2/16}$ and
$\E_{\Pi_{u,w}}\ind_{n\ge1}(1+\rho_T)\ll vuw$.
Thus the contribution from $t<1/2$ and $w<u/2$ to \eqref{eq:double}
is $\ll_D\int_0^\infty vu^3\e^{-vu^2/16}\dd u\ll_D1/v$.
For $t\ge1/2$ and $w<u/2$, use $|R|\ll1/w$ and
$\Pi_{u,w}(n\ge1)\ll vuw$ to get an exponentially small bound.

Dividing by $d_v$ and integrating in $y$ gives the factor
$\sqrt{2\pi}\int_\R\e^{-y^2/2}\dd y/\pi^2=2/\pi$.
This gives the assertion by the definition of $\IR_D$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:finite}]
Dividing $P$ by $P(\varnothing)$ and using \eqref{eq:mixempty}
and Lemma~\ref{lem:mixed} gives
$\limsup E_D(L)\le\IR_D(h_1*h_2)$. For the ordinary bounds use
$W_1/P(\varnothing)$ and $-W_{-1}/P(\varnothing)$ from
Lemma~\ref{lem:repair} and take $D=1$ in Lemma~\ref{lem:mixed}.
On taking the infimum in \eqref{eq:dual} we obtain
\begin{equation*}
 \limsup E_D(L)\le\B_D(s),\qquad
 \liminf f(L)\ge1-\B(s),\qquad \limsup F(L)\le1+\B(s).
\end{equation*}
The reverse bounds were proved in Section~\ref{sec:reverse}.
\end{proof}

\section{Poisson measures and the ordinary sieve}\label{sec:weights}

We pass first to a model in which a point may occur more than once.
Let $\LL$ be a positive measure on $(0,1]$, with
$m=\int t\dd\LL(t)<\infty$. A finite configuration $T$ is a finite
list of points, considered up to permutation. A subset of $T$
is a choice of positions in this list. Define
\begin{equation}\label{eq:mass}
 \mass{P}=\int P\dd\mc
   =P(\varnothing)+\sum_{j\ge1}\frac{1}{j!}
       \int_{(0,1]^j}P(\{x_1,\ldots,x_j\})\prod_{i=1}^j\dd\LL(x_i).
\end{equation}
We use this notation for nonnegative or absolutely integrable
functions. For a Poisson process $\PP$ of intensity $\LL$ the sum
$S$ of the points is finite almost surely. Its first three cumulants
are
\begin{equation*}
              m=\int t\dd\LL(t),\qquad V=\int t^2\dd\LL(t),
               \qquad W=\int t^3\dd\LL(t).
\end{equation*}
If $\LL$ is finite, $\mc$ is the law of $\PP$ divided by its mass
at the empty set.

Use \eqref{eq:flevel} on configurations with $t_J$ the sum of the
chosen points. Define $f(L),F(L),E_D(L)$ as in Section~\ref{sec:finite}
with $\nu$ replaced by $\mc$, taking suprema and infima over
integrable measurable weights. The inequalities and level conditions
are required almost everywhere for each number of points.

\subsection{The points near zero}

We record elementary weights that will be used for both configurations
and primes. Suppose that points of size at most $\eta$ are divided
into the intervals
\begin{equation*}
              (\eta 2^{-j-1},\eta 2^{-j}]\qquad(j\ge0),
\end{equation*}
and let $N_j$ be their counts. Suppose that in each interval they
arise either from a Poisson process or from independent Bernoulli
trials. We assume independence across the intervals.
Let $M_j$ bound both $\E N_j$ and $-\log\Prob(N_j=0)$.
For even integers $k_j$ put
\begin{align}
 U_j&=\sum_{l=0}^{k_j}(-1)^l\binom{N_j}l,\qquad
 H_j=\binom{N_j}{k_j+1},\notag\\
 U^+&=\prod_j U_j,\qquad
 U^-=U^+-\sum_j H_j\prod_{l\ne j}U_l.
 \label{eq:bon}
\end{align}
Bonferroni's inequalities give $0\le U_j-\ind_{N_j=0}\le H_j$ and
$U^-\le e_0\le U^+$. For the lower inequality use telescoping.
Each coefficient in \eqref{eq:flevel} has modulus at most one
since an index in a subtracted term exceeds just one cutoff.
The levels are at most $\eta(1+\sum_j2^{-j}k_j)$.
In the measure with mass one at the empty set the integral of
$H_j$ on its interval is at most
\begin{equation*}
               \e^{M_j}\frac{M_j^{k_j+1}}{(k_j+1)!}.
\end{equation*}
If the sum of these bounds is $\epsilon\le1$, the integrals of
$U^\pm$ are $1+O(\epsilon)$. This follows by multiplying the
individual upper bounds and using positivity. For infinitely
many intervals in \eqref{eq:mass} first restrict to the first
finitely many. Both $U^+$ and $U^+-U^-$ are nonnegative, so the
integrals pass to the limit separately.

\subsection{The Poisson case of the finite theorem}

The following version shows why the same scale occurs for a single
atom and for the measure $\kappa\dd t/t$.
\begin{corollary}\label{cor:poisson}
If $W\to\infty$ and $L=2m+(s+o(1))W^{1/3}$, then
\begin{equation*}
 f(L)\to1-\B(s),\qquad F(L)\to1+\B(s),\qquad E_D(L)\to\B_D(s)
\end{equation*}
for fixed $D>0$. If $s<\crit$, then $f(L)=0$ for all sufficiently
large $W$. For $s<s_D$ we have $E_D(L)\ge1$ for all
sufficiently large $W$. The bounds can be approached with
weights bounded for each fixed $|T|$.
\end{corollary}
\begin{proof}
First take finitely many atoms $t_i$ of masses $\lambda_i$.
Replace each atom by $N$ coordinates of size $t_i$ and probability
$\lambda_i/(N+\lambda_i)$. By averaging over the permutations within
each group, using convexity for $E_D$, we can restrict all three
problems to polynomials
\begin{equation*}
           \sum_{\sum_i j_i t_i\le L} c_{\boldsymbol j}
                          \prod_i\binom{n_i}{j_i}
\end{equation*}
in the counts $n_i$. The mass of the vector $\boldsymbol n$ is
$\prod_i\binom{N}{n_i}(\lambda_i/N)^{n_i}$, increasing to
$\prod_i\lambda_i^{n_i}/n_i!$.

At fixed $\LL,L$ the three optima converge to those for the atoms.
Every admissible polynomial on all counts can be used on
the finite box. Conversely take optimizers in the boxes. Their
absolute sums against the indicated masses stay bounded, by the
sign conditions and comparison with $0$ or $1$ for the first
two problems, and by $\ell_D(x)\ge\min(1,D)|x|$ for the third.
Thus the values at any fixed vector of counts are bounded.
Finite differences bound every coefficient, of which there are
only finitely many. A convergent subsequence gives an admissible
polynomial on all counts, and the objectives converge by domination
by a polynomial times the limiting masses. The cumulants in
\eqref{eq:mw} converge to $m,W$. This proves the assertions for
atoms by Theorem~\ref{thm:finite}, taking $N$ sufficiently large
for each member of a sequence. For the exact zero, if $f(L)>0$
along a subsequence, choose $N$ so large that the finite maximum
is also positive. If $E_D(L)<1$, the same choice with a sufficiently
small approximation error gives a finite minimum below one.

On $[\eta,1]$, $\eta>0$, partition into intervals of length at
most $\Delta$ and move the mass of each to its right endpoint.
A polynomial in these counts preserves the inequalities and does
not increase in level when used on the original points.
In the other direction, average a weight over independent points
in each interval with the prescribed count, using normalized
$\LL$ measure there. This preserves the two signs and can only
decrease the objective in \eqref{eq:loss}. Its level is at most
$L(1+\Delta/\eta)$, as seen by averaging each coefficient of
\eqref{eq:flevel}. The coefficients are integrable for fixed
numbers of points by inversion and finiteness of the restricted
measure. Thus both comparisons lose arbitrarily little in level
as $\Delta\downarrow0$.

For the passage to $(0,1]$, any fixed integrable weight can be
restricted to $[\eta,1]$ with its integral tending to the original
one as $\eta\downarrow0$. This gives one direction in all three
assertions. In particular, restriction preserves a strict
inequality $E_D(L)<1$ for any witness, since the loss is
nonnegative, and eventually preserves a positive lower integral.
For the converse use \eqref{eq:bon} below $\eta$, with
$M_j$ equal to the mass of the $j$th interval. Choose the smallest
even $k_j\ge 20(M_j+j+b)$ where $b\to\infty$ satisfies
\begin{equation*}
       \eta b\to0,\qquad \LL([\eta,1])=o(b).
\end{equation*}
This is possible since $\eta\LL([\eta,1])\to0$ by dominated
convergence. Assign a boundary atom to only one of the two parts.
The levels of $U^\pm$ are
$O(\int_{(0,\eta]}t\dd\LL(t)+\eta b)=o(1)$ and their integrals
are $1+O(\e^{-b})$. For a lower weight $P$ on $[\eta,1]$ use
$(P-1)U^++U^-$. For an upper weight or for \eqref{eq:loss} use
$PU^+$. In each case the error in the objective is at most
\begin{equation*}
          O_D\big(\e^{-b}(\mass{|P|}+\exp(\LL([\eta,1])))\big),
\end{equation*}
where the integral is over the larger points. For near optimizers
$\mass{|P|}\ll_D 1+\exp(\LL([\eta,1]))$ by the comparisons above.
Choose $\eta$ and then $\Delta$ sufficiently small for each member
of the family, reserving one unit of level for these steps.
The changes in $m,W$ can be made $o(1)$ and the change of level
is $o(W^{1/3})$. This proves the corollary.
\end{proof}

\subsection{Equal logarithms}

For $\LL=\lambda\delta_1$, $S$ is Poisson with mean $\lambda$.
The weights of level $R$ are precisely the polynomials in $n=|T|$
of degree at most $\lfloor R\rfloor$, with integral
$\sum_{n\ge0}\lambda^n P(n)/n!$. This is the model considered
by Selberg~\cite{Selberg}, as described by
Brady~\cite{BradyModel}. For integer $R$ let $v_R$
be the supremum of the $\lambda$ giving a positive lower bound.
For $R=2d+1$, Brady~\cite[Theorem~21]{Brady} proved
$d^{1/3}\ll v_R-(d+1)\ll d^{1/2}$. A lower polynomial of positive
integral retains this property at all smaller $\lambda$, by its
sign at the positive integers. Thus applying Corollary~\ref{cor:poisson}
on either side of $\crit$ gives
\begin{equation*}
             v_R=\frac R2-\frac{\crit}2\left(\frac R2\right)^{1/3}
                                       +o(R^{1/3}).
\end{equation*}
At the same time, for $R=2\lambda+(s+o(1))\lambda^{1/3}$, we have
\begin{equation}\label{eq:poisabs}
 \min_{\substack{P(0)=1\\ \deg P\le R}}
     \sum_{n\ge1}\frac{\lambda^n}{n!}\ell_D((-1)^n P(n))
                                 \longrightarrow\B_D(s).
\end{equation}
This is the form of the theorem used for the signed sums.

\subsection{The passage to primes}

In the rest of this section we take $\dd\LL(t)=\kappa\dd t/t$
on $(0,1]$. The proof of the next lemma uses the dimension hypothesis only
as an upper bound. For the larger primes we assign disjoint intervals
of prescribed $\LL$ measure. The sign of the weight allows us to
discard configurations with two points in one interval.

\begin{lemma}\label{lem:transfer}
Let $W_0$ be integrable of level at most $L>1$, and bounded for
each fixed $|T|$. For $u>L$ we have
\begin{equation*}
 f_\kappa(u)\ge\mass{W_0}\quad\text{if }W_0\le e_0,\qquad
 F_\kappa(u)\le\mass{W_0}\quad\text{if }W_0\ge e_0.
\end{equation*}
\end{lemma}
\begin{proof}
Choose $\xi>0$ with $a=u-(1+\xi)L>0$ and fix a small $\eta>0$.
Write $t_p=\log p/\log z$. Uniformly for $\eta\le v\le1$,
\begin{equation*}
 \sum_{v\le t_p\le1}\frac{g(p)}{1-g(p)}
             \le\kappa\log(1/v)+o(1).
\end{equation*}
The bound \eqref{e:dim} gives $g(p)=o(1)$ uniformly in this range
on taking $w=y=p$, and the sum of $-\log(1-g(p))$ satisfies
the stated bound.

For $t_p>\eta$ and $g(p)>0$, take consecutive intervals from
right to left starting at one, in decreasing order of $p$,
of $\LL$ measure $g(p)/(1-g(p))$. The estimate above places
the whole interval belonging to $p$ to the right of $t_p/(1+\xi)$.
Choose one point independently in each interval with distribution
proportional to $\LL$. For a subset of these primes average $W_0$
on the corresponding points. This gives a polynomial $P$ in the
indicators of membership, with a monomial of index $d$ only if
$d\le z^{(1+\xi)L}$, by \eqref{eq:flevel}. Its coefficients are
bounded independently of $z$. At most $(1+\xi)L/\eta$
primes enter such a monomial, so inversion uses only boundedly
many values of $W_0$ with bounded $|T|$.

Select the primes independently with probabilities $g(p)$.
The expectation of $P$ divided by the probability of no selection
is the integral of $W_0$ over the configurations contained in the
allocated intervals with at most one point per interval.
All omitted configurations are nonempty. Thus this ratio is
at least $\mass{W_0}$ for a lower weight and at most $\mass{W_0}$
for an upper weight. Moreover $P$ has the required sign as a
bound for the indicator of no selection.

For $t_p\le\eta$ use \eqref{eq:bon} with $b=\lfloor a/(8\eta)\rfloor$
and $k_j=2(b+j)$. By \eqref{e:dim} each group admits $M_j\ll_{B,\kappa}1$.
Thus the expectations divided by the probability of no small prime
are $1+O(\e^{-b})$ and the levels are at most $\eta(4b+5)<a$.
For an upper weight use $P U^+$. For a lower weight use
$(P-1)U^++U^-$ and subtract the indicator of each prime
with $t_p>\eta$ and $g(p)=0$. The latter subtraction preserves
the expectation and enforces the sign if such a prime occurs.
Since the probability of no large prime is $\gg\eta^\kappa$,
the resulting expectation divided by $V(z)$ is at most
$\mass{W_0}+O_{W_0}(\e^{-b})$ in the upper case and at least
$\mass{W_0}-O_{W_0}(\eta^{-\kappa}\e^{-b})$ in the lower case.
Substitute the indicators of $p\mid n$ and sum against $a_n$.
All divisors occurring are at most $z^u$ and the coefficients of
the remainders are bounded for fixed $\eta$. Letting $\eta\to0$
in the bounds for the main coefficient proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
Now $m=\kappa$ and $W=\kappa/3$. Apply Corollary~\ref{cor:poisson}
at $L-1$ and Lemma~\ref{lem:transfer} at $L$. This gives
\begin{equation*}
       f_\kappa(L)\ge1-\B(s)-o(1),\qquad
       F_\kappa(L)\le1+\B(s)+o(1).
\end{equation*}

For the reverse bounds take $g(p)=\kappa/p$ for $p>2\kappa$
and zero otherwise. Mertens' theorem gives \eqref{e:dim}
with $B$ depending only on $\kappa$. In Theorem~\ref{thm:finite}
use the primes $2\kappa<p\le z$, with sizes $t_p$ and probabilities
$g(p)$. For each fixed $\kappa$, partial summation gives
\begin{equation*}
 m\longrightarrow\kappa,\qquad W\longrightarrow\kappa/3
                                      \qquad(z\to\infty).
\end{equation*}
In fact $\sum g(p)t_p^j\to\kappa/j$ for $j=1,3$, while
$\sum g(p)^2t_p=o(1)$. We may therefore take $z$ arbitrarily
large with $|m-\kappa|+|W-\kappa/3|\le1$. Give the product of
the primes in $T$ mass $X\sigma(T)c(T)$ for $c$ as in
Theorem~\ref{thm:finite}. Equation~\eqref{eq:fixed} gives $r_d=0$
for $d\mid P(z)$, $d\le z^L$, and
$S(\cA,z)/(XV(z))=c(\varnothing)$. If a reverse bound failed
along $\kappa_j\to\infty$, choose $z_j$ for each $\kappa_j$
above the threshold of the putative improved inequality and
large enough for the two moment estimates. The finite theorem
applied to this sequence gives a contradiction. The convergence
is uniform on compact intervals in $s$. Subdivide such an interval
so that the oscillation of $\B$ on each part is small, and use
the monotonicity of $f_\kappa$ and $F_\kappa$ between consecutive
endpoints.

Finally take $s_-<\crit<s_+$. At $s_-$ the same argument gives
$c(\varnothing)=0$ exactly for each sufficiently large $\kappa$
and arbitrarily large $z$. Since $B$ depends only on $\kappa$
and every permitted remainder vanishes, \eqref{e:def} fails at
this level. At $s_+$ the limit of the lower function is positive.
Thus for all sufficiently large $\kappa$,
\begin{equation*}
 2\kappa+s_-(\kappa/3)^{1/3}\le\beta(\kappa)
                 \le2\kappa+s_+(\kappa/3)^{1/3}.
\end{equation*}
Letting $s_-,s_+\to\crit$ proves the formula with
$c_*=-\crit/3^{1/3}$. Section~\ref{sec:constant} gives its bounds.
\end{proof}

\section{Proof of the bound in dimension two}\label{sec:two}

We take $\kappa=2$. The factor $1-|T|/4$ in our weight will take
care of all configurations with at least four points. For each
$x\in T$ we subtract a square depending on the remaining points.
We choose it so that the weight vanishes on singletons.
There are then only two inequalities to verify.

\subsection{A Poisson isometry}

We continue to use the measure $\dd\LL(x)=\kappa\dd x/x$
and the notation of \eqref{eq:mass}. Grouping configurations
by the numbers of chosen and unchosen points gives
\begin{equation*}
 \int\sum_{U\subseteq T}V(U,T\setminus U)\dd\mc(T)
     =\iint V(U,T')\dd\mc(U)\dd\mc(T').
\end{equation*}
Let $\PP$ be a Poisson process with intensity $\LL$ and let
$S=\sum_{x\in\PP}x$. This sum is finite almost surely since
$\E S=\kappa$. For a bounded function $f$ of the process define
\begin{equation}\label{eq:Q}
 Q_f(T)=\sum_{U\subseteq T}(-1)^{|U|}\E f(\PP+U),
\end{equation}
where $\PP+U$ denotes the process with the points of $U$ adjoined.
If $f$ vanishes for sums exceeding $a$, then $Q_f$ has level
at most $a$. We shall often indicate the function of the process
by writing, for example, $Q_{f(S)}$.

The following identity allows us to integrate the squares of
these weights without computing their coefficients.
\begin{lemma}\label{lem:iso}
For bounded complex functions $f,g$ and nonnegative $w$,
\begin{align}
 \mass{Q_f\overline{Q_g}}&=\E f(\PP)\overline{g(\PP)},\label{eq:iso}\\
 \mass{|Q_f|^2\sum_{x\in T} w(x)}
   &=\int w(x)\E|f(\PP)-f(\PP+\{x\})|^2\dd\LL(x).
   \label{eq:energy}
\end{align}
\end{lemma}
\begin{proof}
Equation \eqref{eq:iso} is the isometry of Last and
Penrose~\cite[Theorem~1.1]{LP}, extended by complex linearity
in the first factor and conjugate linearity in the second.
The sign $(-1)^{|T|}$ relating their differences to
\eqref{eq:Q} cancels. For \eqref{eq:energy}, distinguish one point
in \eqref{eq:mass} and apply \eqref{eq:iso} to the difference at
that point.
\end{proof}

In particular, if $p(h)=\Prob(S\le h)$ for $h>0$ and
$Y_h=Q_{\ind_{S\le h}}/p(h)$, then
\begin{equation}\label{eq:step}
       Y_h(\varnothing)=1,\qquad \mass{Y_h^2}=1/p(h).
\end{equation}
Here $p(h)>0$, since the sum of the points below $\eta$ has
mean $\kappa\eta$ and is independent of the event that no point
lies above $\eta$.
\subsection{A polynomial formula}

Write $J=\sum_{x\in\PP}x^2$ and $C=2\Prob(S\le1)>0$. For a
polynomial $p(t,w)$ write $p_+(t,w)=p(t,w)\ind_{t\ge0}$ and put
\begin{equation*}
 (\mathcal Lp)(t,w)=2\int_1^t p(t-u,w+u^2)\frac{\dd u}u\quad(t>1),
 \qquad \widetilde p=p+\mathcal Lp,
\end{equation*}
where $\mathcal Lp=0$ for $t\le1$. We use the same truncation
convention for $\widetilde p$. For $h\ge0$ define a linear
functional on monomials of degree at most two in $w$ by
\begin{equation}\label{eq:Rh}
 R_h(t^jw^q)=\frac{c_qj!h^{j+2q+2}}{(j+2q+2)!},\qquad
 (c_0,c_1,c_2)=(1,2,16).
\end{equation}
Set $R_h=0$ for $h<0$.

The purpose of $\mathcal L$ is to replace a truncated moment of
the process on $(0,1]$ by a power of $h$.
\begin{lemma}\label{lem:Rh}
For $0\le h\le2$ we have
\begin{equation}\label{eq:Rextension}
 C^{-1}\E\widetilde p_+(h-S,J)=R_h p.
\end{equation}
\end{lemma}
\begin{proof}
Extend the process to $(0,2]$ and denote the new sums by $S_2,J_2$.
For $S_2\le h$ there can be at most one point above one. Since the
probability of no such point is $1/4$, the left side of
\eqref{eq:Rextension} equals $4C^{-1}\E p_+(h-S_2,J_2)$.
By scaling and the probability of no point in $(h,2]$,
$\Prob(S_2\le h)=(h/2)^2\Prob(S\le1)$. This proves the formula for
$q=0$ by integration. For $q=1$ distinguish the point contributing
to $J_2$, which gives $2\int_0^h uR_{h-u}(t^j)\dd u$. For $q=2$
the terms from equal and distinct points give, respectively,
\begin{equation*}
 2\int_0^h u^3 R_{h-u}(t^j)\dd u,\qquad
 4\iint_{\substack{u,v>0\\u+v\le h}}uv R_{h-u-v}(t^j)\dd u\dd v.
\end{equation*}
The coefficients in \eqref{eq:Rh} are therefore $2$ and $12+4$.
\end{proof}

We shall also write $R_h p=4C^{-1}\E p_+(h-S_2,J_2)$ for other
integrable functions when $0\le h\le2$.

\subsection{The choice of the squares}

A point $y$ adjoined to the process changes the argument involving
$S$ by $-y$ and adds $y^2$ to $J$. Thus a term linear in $J$
allows us to vary the values at pairs and triples without increasing
the level. Put $a=3/2$, $b_x=2-x/2$ and take
\begin{align*}
 f(t)&=12t+13t^3,\\
 p_x(t,w)&=r(x)-11xt+22t^2-13t^3+(12-11x+11xt)w.
\end{align*}
For $u\ge0$ put
\begin{align*}
 P(u)&=R_u f=2u^3+\tfrac{13}{20}u^5,\\
 B_x(u,w)&=R_u\big(p_x(t,w+v)\big)\\
 &=\tfrac12 r(x)u^2-\tfrac{11}{6}xu^3+\tfrac{34-11x}{12}u^4
  +\tfrac{11x-39}{60}u^5
  +w\left(\tfrac{12-11x}{2}u^2+\tfrac{11x}{6}u^3\right),
\end{align*}
where $R_u$ acts on $t,v$. We use $P,B_x$ also for the polynomials
on the whole line and use a subscript $+$ for their truncations.
Determine $r(x)$ by
\begin{equation}\label{eq:rchoice}
       B_x(b_x,0)=\frac{P(a)-P(a-x)}x .
\end{equation}
At $x=0$ we use the derivative $P'(a)$. The coefficient of $r(x)$ is
$b_x^2/2$, so $r$ is continuous on $[0,1]$.

Take $A=Q_{\widetilde f_+(a-S)}$ and
$K_x=xQ_{(\widetilde p_x)_+(b_x-S,J)}$. Our lower weight before
normalization is
\begin{equation}\label{eq:two-weight}
 W(T)=\left(1-\frac{|T|}{4}\right)A(T)^2
             -\frac34\sum_{x\in T}K_x(T\setminus\{x\})^2 .
\end{equation}
The two terms have level at most four since $1+2a=x+2b_x=4$.

For a function $F$ of two variables write
\begin{equation*}
 D_T F(h)=\frac{1}{\prod_{y\in T}y}
  \sum_{U\subseteq T}(-1)^{|U|}F\left(h-t_U,\sum_{y\in U}y^2\right).
\end{equation*}
The second argument is omitted when it is absent.
By Lemma~\ref{lem:Rh}, after division by $C\prod_{y\in T}y$ the
values $A(T)$ and $K_x(T\setminus\{x\})$ are
$D_TP_+(a)$ and $D_{T\setminus\{x\}}(B_x)_+(b_x)$, respectively.
In particular, $W(\varnothing)=C^2P(a)^2$ and \eqref{eq:rchoice}
makes $W$ vanish on singletons.

The cubic and quintic in $P$ have nonnegative second and third
derivatives after truncation, almost everywhere. Since the second
derivative is absolutely continuous on bounded intervals, the integral
formula for differences gives $D_TP_+(a)\ge0$ for $|T|=2,3$.
Cauchy's inequality now reduces the sign of \eqref{eq:two-weight}
to the next lemma, since $3\alpha_n^2/(4n)\ge1-n/4$.

\begin{lemma}\label{lem:two-sign}
For $n=|T|=2,3$ and $\alpha_2=6/5$, $\alpha_3=1$, we have
\begin{equation}\label{eq:two-sign}
 \sum_{x\in T}D_{T\setminus\{x\}}(B_x)_+(b_x)
                -\alpha_nD_TP_+(a)>\frac1{50}.
\end{equation}
\end{lemma}

\begin{proof}
We use a few Bernstein coefficients. In degree $d$ the $i$th
coefficient of $\sum a_j x^j$ on $[0,1]$ is
$\sum_{j\le i}a_j\binom ij/\binom dj$. The polynomial lies
between the extreme coefficients, by expansion in
$\binom di x^i(1-x)^{d-i}$. We shall use
\begin{equation}\label{eq:rlines}
      \ell(x)=\frac{5+15x}{2}\le r(x)\le\ell(x)+\frac12.
\end{equation}
On multiplying $r-\ell$ and $r-\ell-1/2$ by $(4-x)^2$,
\eqref{eq:rchoice} gives polynomials of degree six. The smallest
coefficient of the first is $31/20$ and the largest of the second
is $-59/20$.

For $T=\{x,y\}$ the arguments of $B_x,B_y$ are positive. Replacing
$P_+$ by $P$ decreases $D_TP_+(a)$ by
$P((x+y-a)_+)/(xy)<1/3$, since $x+y-a\le xy/2$.
Write $B_x^0$ for $B_x$ with $r(x)$ replaced by $\ell(x)$.
This replacement decreases the marked sum, the multiplier of $r(x)$
being $b_x-y/2$. It suffices to bound from below
\begin{equation*}
 D_{\{y\}}B_x^0(b_x)+D_{\{x\}}B_y^0(b_y)
                  -\tfrac65\left(D_{\{x,y\}}P(a)+\tfrac13\right).
\end{equation*}
This is a symmetric polynomial $Q(x,y)$ of degree at most five.
Applying the coefficient formula in each variable gives
\begin{equation*}
 \min_{0\le i\le j\le5}\
 \sum_{h\le i,\,k\le j}[x^hy^k]Q\,
   \frac{\binom ih\binom jk}{\binom 5h\binom 5k}
     =\frac{5647}{2400},
\end{equation*}
with the minimum at $(2,3)$.

Let $T=\{x,y,z\}$. We first show that omitting all truncations
can only decrease the left side of \eqref{eq:two-sign}.
Put $s=x+y+z-a$, $u_x=(s-(1+x)/2)_+$, with the same convention
for $y,z$. On multiplying by $xyz$ the change from the polynomial
expression to the truncated one is
\begin{equation}\label{eq:truncchange}
 P(s_+)-\sum_{x\in T}P((s-x)_+)
       -\sum_{x\in T}x B_x(-u_x,y^2+z^2),
\end{equation}
where in each summand $y,z$ denote the other two points.
If $s>0$ then $\sum_{x\in T}(s-x)_+\le s$. For two positive
terms use $s\le x+y$ and for three use $s\le3/2$.
This proves the assertion for $s\le1/2$, since then $u_x=0$
and $P$ is superadditive on $[0,\infty)$.

For $s>1/2$ write $v=s-1/2$. We have $(s-x)_+\le1/2$,
$x\ge v$ and $u_x\le v/2$. The first two terms of
\eqref{eq:truncchange} together are at least
\begin{equation*}
 2s(s^2-1/4)=2v(v+1/2)(v+1)\ge(3+2\sqrt2)v^2.
\end{equation*}
If $u_x>0$, then $y+z>b_x\ge3/2$, so $1<y^2+z^2\le2$.
Using $u_x\le1/2$ and \eqref{eq:rlines}, we get
\begin{equation*}
 \frac{B_x(-u_x,y^2+z^2)}{u_x^2}
 \le\frac{r(x)}2+12-11x+\frac{34}{48}+\frac{39}{480}
 \le \frac{29}{4}(2-x).
\end{equation*}
The two terms with $11xu_x/6$ have nonpositive sum here.
Since $x(2-x)\le1$, the last sum in \eqref{eq:truncchange}
is at most $87v^2/16$. This proves the assertion.

In the polynomial expression the coefficient of $r(x)$ is one.
Replace $B_x$ by $B_x^0$ and put
\begin{equation*}
 t=x+y+z,\quad p=xy+yz+zx,\quad q=xyz,\quad V=t^2/3-p,\quad U=t^3/27-q .
\end{equation*}
Expansion of the differences gives the lower bound
\begin{equation*}
 h(t/3)+\frac{11}4V^2
       -\frac{-66t^2+131t-34}{12}V-\frac{121t-231}{12}U ,
\end{equation*}
where
\begin{equation*}
 h(w)=\frac{15}4+34w-223w^2+\frac{2981}8w^3-\frac{1441}8w^4 .
\end{equation*}
We have $V\ge0$ and $tV/9\le U\le4tV/9$, by $tp\ge9q$
and Schur's inequality $t^3+9q\ge4tp$. Thus the last two terms
in the lower bound are together at least $-8V/5$, since
\begin{equation*}
 \frac1{108}\max\{-473t^2+948t-306,\,-110t^2+255t-306\}<\frac85.
\end{equation*}
The smallest Bernstein coefficients of $h(w/2)$ and
$h((1+w)/2)$ in degree four are $69/256$ and $41/128$.
It follows that the left side of \eqref{eq:two-sign} is at least
$69/256-64/275>1/50$.
\end{proof}

\subsection{The integral of the weight}

Only three scalar integrals remain. For a polynomial $p$ linear
in its second argument put
\begin{equation*}
 I_h(p)= C^{-1}\E\left(\widetilde p_+(h-S,J)^2\right).
\end{equation*}
Write $g(t)=\widetilde f_+(t)$ and denote the density of $S$
divided by $C$ on $(0,2)$ by $\rho$. By the proof of
Lemma~\ref{lem:Rh}, $\rho(t)=t-(\mathcal L e)(t)$, where $e(t)=t$.
The density for the extended process after multiplication
by $4/C$ is $t$, and any point exceeding one leaves a sum below
one. Lemma~\ref{lem:iso} gives
\begin{align}
 C^{-1}\mass{W}&=N-E-G,\label{eq:two-integral}\\
 N&=I_a(f),\qquad G=\tfrac32\int_0^1 xI_{b_x}(p_x)\dd x,\notag\\
 E&=\frac12\int_0^a \rho(a-t)\int_0^1
                (g(t)-g(t-x))^2\,\frac{\dd x}x\dd t .\notag
\end{align}
In particular $W$ is integrable, since $g$ is Lipschitz on
$(-\infty,a]$.

For $0\le h\le2$ extend $R_h$ to bounded measurable functions
on $[0,h]\times[0,h^2]$ by
\begin{equation*}
 R_h F=\frac4C\E\big[\ind_{S_2\le h}F(h-S_2,J_2)\big],
\end{equation*}
where the integrand is understood to vanish off the event
$S_2\le h$. By the proof of Lemma~\ref{lem:Rh} this agrees
with \eqref{eq:Rh}. In particular $R_h$ is positive of mass
$h^2/2$. With
$D_p(t,w)=(\mathcal Lp)(1+t,w)$ we have for $1\le h\le2$
\begin{equation}\label{eq:twonorm}
 I_h(p)=R_h(p^2)+R_{h-1}\left(2p(1+t,w)D_p+D_p^2-D_{p^2}\right).
\end{equation}
To see this, write $\widetilde p^{\,2}$ as $\widetilde{p^2}$ plus
the difference of these two functions. Apply \eqref{eq:Rextension}
to $\widetilde{p^2}$. The difference vanishes for $t<1$, so only
sums up to $h-1\le1$ occur in its expectation. For such sums
extending the process adds only the factor $1/4$ from the probability
of no extra point.

To check the three integrals by polynomial arithmetic, replace $1/u$
in $\mathcal L$ and $1/b_x$ in the formula for $r(x)$ after solving
\eqref{eq:rchoice} by
\begin{equation*}
 \omega(u)=\frac23\sum_{i=0}^{19}(1-2u/3)^i .
\end{equation*}
Use this replacement also in $\rho$ and $g$. Denote the resulting
quantities in \eqref{eq:two-integral} and \eqref{eq:twonorm} by a
superscript $*$. We obtain
\begin{equation}\label{eq:twovalues}
 261.852<N^*<261.853,\qquad
 108.650<E^*<108.651,\qquad
 152.970<G^*<152.971 .
\end{equation}

Here are details for reproducing \eqref{eq:twovalues}. For $N^*,G^*$
use \eqref{eq:Rh} and \eqref{eq:twonorm}, expanding
$p(t-u,w+(1+u)^2)\omega(1+u)$ in powers of $t-u,u,w$
in the formula for $D_p^*$. Integrate $(t-u)^ju^k$ from $0$ to $t$
as $j!k!t^{j+k+1}/(j+k+1)!$, and replace $x^i$ in the outer integral
by $1/(i+1)$. For $E^*$ split the outer interval at $1/2,1$
and the inner one at $x=t$ if $t\le1$ and $x=t-1$ otherwise.
On each piece expand the squared difference in powers of $x$.
The constant coefficient vanishes on the piece touching $x=0$.
On the remaining piece it contributes $-f(t)^2\log t$ if $t\le1$
and $-D_f^*(t-1)^2\log(t-1)$ otherwise. Use
\begin{equation*}
 \int_0^b t^j\log t\dd t
   =\frac{b^{j+1}}{j+1}\left(\log b-\frac1{j+1}\right)
       \quad(b=1/2,1).
\end{equation*}
The result is $c+d\log2$ with
$108.68229<c<108.68230$ and $-0.04604<d<-0.04603$.
These rules suffice for all the rational calculations.
For example $0.6931<\log 2<0.6932$ suffices for the second pair
of inequalities in \eqref{eq:twovalues}.

For the errors put $\epsilon=3^{-20}$. On $[1,2]$ we have
$0\le1-u\omega(u)\le\epsilon$, so
$|r-r^*|\le2\epsilon |r|<40\epsilon$. Throughout the expectations
in \eqref{eq:twonorm} the sum of squares is at most four,
including the extra point in $\mathcal L$. For $p=f,p_x$
both $p,p^*$ are bounded by $400$ in absolute value.
Thus $|D_p|,|D_p^*|\le800$,
$|D_p-D_p^*|\le900\epsilon$ and
$|D_{p^2}-D_{p^2}^*|\le4\cdot10^5\epsilon$.
The two masses in \eqref{eq:twonorm} are at most $2$ and
$1/2$. Thus $|I_h-I_h^*|/\epsilon$ is at most
\begin{equation*}
 2\cdot 800\cdot40+
 \tfrac12(2\cdot40\cdot800+2\cdot400\cdot900+
            1600\cdot900+4\cdot10^5)<2\cdot10^6.
\end{equation*}
Also $|\rho-\rho^*|\le2\epsilon$.
On $t\le a$ the derivatives of $g,g^*$ have absolute value at most
$300$ almost everywhere and differ by at most $200\epsilon$,
by differentiation under the integral and $f(0)=0$.
Hence $|E-E^*|<10^6\epsilon$ by bounding the differences over
an interval of length $x$. The total error is less than
$10^7\epsilon<1/100$. Together with \eqref{eq:twovalues} this yields
\begin{equation*}
           C^{-1}\mass{W}>0.230-10^7/3^{20}>11/50.
\end{equation*}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
To decrease the level we extend the interval of points to
$(0,c]$. For $h=149/100$, $c=1199/1198$ and $T_0=T\cap(0,1]$ put
\begin{equation*}
 W_c(T)=\frac{W(T_0)}{W(\varnothing)}
                     -|T\setminus T_0|Y_h(T_0)^2 .
\end{equation*}
The square cancels the value one when $T_0$ is empty and
$T$ is not. For $T_0\ne\varnothing$ use Lemma~\ref{lem:two-sign}.
The new term has level at most $c+2h<4$. Applying
Lemma~\ref{lem:Rh} to the constant polynomial one and using
$p(t)=Ct^2/2$ for $0\le t\le1$ gives
\begin{equation*}
 \frac{p(h)}C=\frac{h^2}2-\int_1^h(h-u)^2\frac{\dd u}u
        \ge\frac{h^2}2-\frac{(h-1)^3}3>\frac{21}{20}.
\end{equation*}
On $(1,c]$ the total mass is $c^2$ and the mean number of points
after normalization is $2\log c$. By \eqref{eq:step} and
$P(a)^2<137$, the integral of $W_c$ is
\begin{equation*}
 c^2\left(\frac{\mass W}{C^2P(a)^2}-\frac{2\log c}{p(h)}\right)
   >\frac{c^2}{C}\left(\frac{11}{6850}-\frac{40}{21\cdot1198}\right)>0 .
\end{equation*}
Dividing every point by $c$ preserves the integral and reduces
the level to $4/c$. By Lemma~\ref{lem:transfer},
$\beta(2)\le4-4/1199<4-1/300$.
\end{proof}

\section{Restrictions on the prime factors of a modulus}\label{sec:twisted}

We assign a cost to each prime factor of a modulus.
In the rest of the paper write $L=\log X$ and $t_v=(\log v)/L$.
Let $\Q=\Q_X$ be a set of primes $q\le X$ with
$b=\sum_{q\in\Q}1/q\to\infty$. For $q\in\Q$ choose
$c_0\le c_q\le1$, with $c_0>0$ fixed. Put
\begin{equation*}
 c(d)=\sum_{\substack{q\mid d\\q\in\Q}}c_q,\qquad
 m_{\Q}=\sum_{q\in\Q}\frac{c_q}q,\qquad
 W_{\Q}=\sum_{q\in\Q}\frac{c_q^3}q,\qquad
 \D_K=\{d:c(d)\le K\}.
\end{equation*}
We take $K=K_X\ge0$. Thus for $c_q=1$ we have
$c(d)=\om_\Q(d)$, the number of distinct prime factors of $d$
belonging to $\Q$, and $m_\Q=W_\Q=b$.

Fix $0<\gamma\le1$ and $0<\theta<1$ with $\gamma+\theta\ge1$.
For $0<\gamma<1/2$ set $\eta_\gamma=3/20$. The ordinary
hypothesis is that for each $0<\sigma<\gamma$ and $A>0$,
\begin{equation}\label{eq:ord}
 \sum_{d\le X^\sigma}
 \left|\sum_{\substack{n\le X\\d\mid n}}a_n-X/d\right|
              \ll_{\sigma,A}XL^{-A}.
\end{equation}
For each $0<\sigma<\theta$ we require
\begin{equation}\label{eq:sign}
 \sum_{\substack{d\le X^\sigma\\ d\in\D_K}}
       \omega_0(d)\left|\sum_{\substack{n\le X\\d\mid n}}
                               \mu(n)a_n\right|=o(X/L),
\end{equation}
where $\omega_0(d)=1$ for equal costs and
$\omega_0(d)=3^{\om_\Q(d)}$ otherwise. In the former case we
may suppose $c_q=1$ by dividing $K$ and all costs by their common
value. Both $m_\Q$ and $W_\Q^{1/3}$ scale in the same way.
Only sums at the endpoint $X$ are used. In the construction of
examples we shall also estimate partial sums. Write
\begin{equation*}
 S_d(v,Y)=\sum_{\substack{m\le Y\\d\mid m}}v_m,\qquad
 (\mu a)_m=\mu(m)a_m.
\end{equation*}

\begin{theorem}\label{th:recover}
Let $K=2m_\Q+(s+o(1))W_\Q^{1/3}$ for fixed $s\in\R$.
For any fixed $D>0$, weights $0\le a_n\le1+D$ satisfying
\eqref{eq:ord} and \eqref{eq:sign} have
\begin{equation*}
 1-\B_D(s)\le\liminf P_X(a)\le\limsup P_X(a)
                  \le 1+D\B_{1/D}(s).
\end{equation*}
If $(1+\eta_\gamma)^{-1}\le D\le1+\eta_\gamma$, every
$\lambda$ in \eqref{eq:caprange} is attained as a limit by
weights $a_n\in\{0,1+D\}$, possibly depending on $X$.
Writing $\tau$ for the divisor function, one can require
\begin{align}
 \sum_{d\le X^\sigma}\tau(d)^J\sup_{0\le Y\le X}
 \left|S_d(a,Y)-Y/d\right|
       &\ll_{\sigma,J,A}XL^{-A}\qquad(\sigma<\gamma),\label{eq:strong}\\
 \sum_{d\le X^\sigma,\,d\in\D_K}\tau(d)^J\sup_{0\le Y\le X}
 \left|S_d(\mu a,Y)\right|
       &\ll_{\sigma,J,A}XL^{-A}+\frac{X}L\e^{-b\log b}
                    \quad(\sigma<1)\label{eq:caperror}
\end{align}
for each $J,A>0$. For $s<s_D$ and $\lambda=0$, one may
take $a_p=0$ for every prime. In all cases we may require
\begin{equation}\label{eq:primeuniform}
 \sup_{0\le Y\le X}\left|\sum_{p\le Y}a_p\log p-\lambda Y\right|=o(X).
\end{equation}
If $\Q$ consists of the primes up to $X$ in a fixed set with
fixed costs, one sequence suffices for all $X$.
\end{theorem}

For example, count a prime $q\equiv1\bmod 4$ once and a prime
$q\equiv3\bmod 4$ with weight $1/2$. Then the critical range is
\begin{equation*}
 K=\tfrac32\log\log X+(s+o(1))
                       \big(\tfrac9{16}\log\log X\big)^{1/3}
\end{equation*}
by Mertens' theorem in progressions. If we count only primes
$q\equiv1\bmod 4$ with unit cost, then
$K=\log\log X+(s+o(1))(\tfrac12\log\log X)^{1/3}$ and the
factor $\omega_0$ is one. In both cases the last term in
\eqref{eq:caperror} saves every power of $\log X$.
When $b$ grows arbitrarily slowly this term is still $o(X/L)$.
In particular the estimates for the examples imply
\eqref{eq:ord} and \eqref{eq:sign}, since $\omega_0\le\tau^2$.

\subsection{A coefficient estimate}

Put $r(n)=a_n-1$, so that $-1\le r(n)\le D$.
For every fixed $\sigma<1$ and $A>0$ we have
\begin{equation}\label{eq:multmu}
 \sup_{0\le Y\le X}\left|\sum_{\substack{n\le Y\\v\mid n}}\mu(n)\right|
             \ll_{\sigma,A}\frac X{vL^A}\qquad(v\le X^\sigma).
\end{equation}
We need only consider squarefree $v$. Write $n=vm$. After removing
$\mu(v)$ use
\begin{equation*}
 \mu(m)\ind_{(m,v)=1}=\sum_{\substack{ab=m\\\rad(a)\mid v}}\mu(b),
\end{equation*}
where $\rad(a)$ is the product of the distinct primes dividing $a$.
Put $U=X/v$. For $a\le\sqrt U$ the prime number theorem for $\mu$
gives a bound $\ll_{\sigma,A}U/(aL^{A+2})$ for the inner sum,
using the trivial bound for endpoints below $U^{1/4}$.
The sum of $1/a$ in this range is $O(L)$. For the tail use
\begin{equation*}
 \sum_{\substack{a>\sqrt U\\\rad(a)\mid v}}\frac1a
 \le U^{-1/4}\prod_{p\mid v}(1-p^{-1/2})^{-1}
 \le U^{-1/4}\exp(O(\sqrt L)),
\end{equation*}
since $\om(v)\ll L$.

Consequently \eqref{eq:ord} and \eqref{eq:sign} hold for $r$
with the main term in \eqref{eq:ord} replaced by zero. In
\eqref{eq:ord} we may also insert a fixed power of $\tau(v)$.
To see this, use Cauchy's inequality, the trivial bound
$\ll_D X/v$ and $\sum_{v\le X}\tau(v)^j/v\ll_j(1+L)^{2^j}$ for
positive integers $j$. Here $\tau(v)^j\le\tau_{2^j}(v)$, where
$\tau_k$ counts ordered factorizations into $k$ positive integers.
We have no such margin in the second estimate. The following
coefficient bound will allow us to use it without a loss.

\begin{lemma}\label{lem:newton}
Let $P(t)=\sum_{l=0}^k p_l\binom tl$ and
$M=\sum_{n\ge0}\lambda^n|P(n)|/n!$. If $\lambda\to\infty$
and $k\le 2\lambda+(s+o(1))\lambda^{1/3}$, with fixed $s$, then
\begin{equation*}
   \max_{l\le k}|p_l|
       \le \big(\exp\{2(s_+)^{3/2}/3\}+o(1)\big) M ,
                \qquad s_+=\max(s,0).
\end{equation*}
\end{lemma}

\begin{proof}
Up to $l\le\lambda$ the assertion follows from finite differences,
since $\binom li i!/\lambda^i\le1$. We may enlarge $k$ by padding
with zeros and assume $(k-2\lambda)/\lambda^{1/3}\to s$.
The polynomial
\begin{equation*}
 Q(z)=\sum_{l=0}^k p_l\frac{(\lambda z)^l}{l!}
      =e^{-\lambda z}\sum_{n\ge0}P(n)\frac{(\lambda z)^n}{n!}
\end{equation*}
satisfies $|Q(z)|\le M e^{-\lambda\Re z}$ on the unit circle.
The reversed polynomial $Q^*(z)=z^k Q(1/z)$ has the same bound
there, and hence on the closed disk by the maximum principle
applied to $e^{\lambda z}Q^*(z)$. For $m=k-l$ and $0<r\le1$,
Cauchy's formula gives
\begin{equation*}
 |p_l|\le M\frac{l!}{\lambda^l r^m}\frac1{2\pi}
                   \int_{-\pi}^{\pi}e^{\lambda r\cos t}\dd t .
\end{equation*}
The mean is $O(e^v/\sqrt{1+v})$ at $v=\lambda r$, and is
$(1+o(1))e^v/\sqrt{2\pi v}$ as $v\to\infty$, by scaling
$t$ by $1/\sqrt v$ and dominated convergence.

For $l>\lambda$ and $m\ge\lambda$ use $r=1$. Here
$l-\lambda=O_s(\lambda^{1/3})$, so Stirling gives the bound
$(1+o(1))M$. For $0\le m<\lambda$ take $r=m/\lambda$ by a limit
at zero. Put $x=l/\lambda$, $y=m/\lambda$ and
$g_0(x)=x\log x-x$ with $g_0(0)=0$. The resulting bound is
\begin{equation*}
 O\left(M\sqrt{\frac{l}{1+m}}\right)
                  \exp\{\lambda(g_0(x)-g_0(y))\}.
\end{equation*}
If $x$ stays away from one this is exponentially small, since
$g_0(1+d)-g_0(1-d)<0$ for $0<d\le1$, by differentiating.
For $x=1+d\to1$ the prefactor is $(1+o(1))M$. Set
$w=d\lambda^{1/3}$. Taylor expansion, using
$y=1-d+(s+o(1))\lambda^{-2/3}$, gives
\begin{equation*}
 \lambda(g_0(x)-g_0(y))=s w-w^3/3+o(1+w^3).
\end{equation*}
For unbounded $w$ tending to infinity this tends to $-\infty$,
and the maximum over bounded $w\ge0$ is at most
$2(s_+)^{3/2}/3+o(1)$. This proves the uniform assertion.
\end{proof}

\subsection{The polynomial on the selected primes}

Put
\begin{equation*}
 \br=\{q\in\Q:q\le X^{1/b^4}\},\qquad R=\prod_{q\in\br}q,\qquad
 \lambda=\sum_{q\in\br}1/q.
\end{equation*}
By Mertens' theorem $0\le b-\lambda\le4\log b+O(1)$.
We reserve $J_0=\lceil b^{1/4}\rceil$ units of cost for primes
outside $\br$ and put $K_0=K-J_0$. Since $W_\Q\asymp b$, this
leaves $K_0=2m_\Q+(s+o(1))W_\Q^{1/3}$.

Identify divisors $d\mid R$ with their sets of prime factors.
For $E=D$ or $1/D$ and fixed $\epsilon>0$ there is a polynomial
\begin{equation}\label{eq:binexp}
 P(d)=\sum_{j\mid d}p_j,\quad p_1=1,\quad
 p_j=0\ \ (c(j)>K_0),\quad |p_j|\ll \omega_0(j)
\end{equation}
such that, with $Z(d)=\mu(d)P(d)$,
\begin{equation}\label{eq:polycost}
 \sum_{\substack{d\mid R\\d>1}}\frac{\ell_E(Z(d))}d
       \le\B_E(s)+\epsilon,\qquad
 \sum_{d\mid R}\frac{|P(d)|}d\ll1 .
\end{equation}
Here and in the rest of the proof of the bounds, the implied
constants may depend on $\epsilon,s,D,c_0,\gamma$ and $\theta$.
For $c_q=1$ take $P(d)=P_0(\om(d))$ from \eqref{eq:poisabs}
at $\lambda$ and degree $\lfloor K_0\rfloor$. We have
$\sum_{d\mid R,\,\om(d)=l}1/d\le\lambda^l/l!$ and
$K_0=2\lambda+(s+o(1))\lambda^{1/3}$. In the expansion of
$P_0$ in Lemma~\ref{lem:newton}, $\binom{\om(d)}l$ counts
the divisors $j\mid d$ with $\om(j)=l$. The lemma gives the
coefficient bound since $\ell_E(x)\ge\min(E,1)|x|$.

In general take the primes of $\br$ as coordinates with
probabilities $1/(q+1)$ and sizes $c_q$. Then $\nu(d)=1/d$
and the two parameters in \eqref{eq:mw} differ from
$m_\Q,W_\Q$ by $O(\log b)$, since $\sum_q q^{-2}<\infty$.
Use the normalized product \eqref{eq:productP} in the proof of
Theorem~\ref{thm:finite}, with the smoothing of Section~\ref{sec:upper}.
Choose the two test functions to within $\epsilon/2$ of the
infimum in \eqref{eq:dual}. This proves \eqref{eq:polycost}.

For \eqref{eq:binexp}, a set $U$ in the expansion of either
factor has $O(b)$ primes since $c_q\ge c_0$. Conditioning on
their presence removes at most $\sum_{q\in U}1/q\ll\log b$
from the variance before division by $r^2$ in
Section~\ref{sec:upper}. That variance is $\asymp b$.
The bound for the integral of the characteristic function on
intervals of length $r$ in the proof of \eqref{eq:smooth}
therefore still holds. By Fourier inversion the conditional
expectation of $h_i^*$ is $O(d_v)$ uniformly under translation,
and the primitives are bounded. Each coefficient in the product
is a sum over at most $3^{\om(j)}$ pairs of sets with union $j$.
Division by the value in \eqref{eq:mixempty} proves the claim.

\subsection{The two divisor estimates}

For squarefree $n$ write $d=(n,R)$ and $u=n/d$. Unless indicated
otherwise we sum over
\begin{equation}\label{eq:good}
 X/L^{1000}\le n\le X,\qquad \mu^2(n)=1,\qquad
 \om(d)\le N=\lceil b^2\rceil .
\end{equation}
Then $d\le X^{N/b^4}$ and $t_u=1+o(1)$ uniformly.
For a smooth function $F$ of compact support on $\R$ put
\begin{equation*}
 D_F(u)=\sum_{e\mid u}\mu(e)F(t_e).
\end{equation*}
We begin with a mean value estimate. If
$f$ is nonnegative and multiplicative with $f(p)\le12$, then
\begin{equation}\label{eq:logmark}
 \frac L X \sum_{\substack{X^{1/4}\le u\le X/d\\(u,R)=1}}
             \mu^2(u)f(u)
 \ll\frac1d\exp\left(\sum_{\substack{p\le X\\p\notin\br}}
                                     \frac{f(p)}p\right).
\end{equation}
Insert $4\log u/L$, write $\log u=\sum_{p\mid u}\log p$ on the
squarefree terms and sum over $p$ first using
$\sum_{p\le y}f(p)\log p\ll y$. Summation over $u/p$ gives the
product bound.
We may also take $R=1$ and $\br$ empty in this estimate.
At frequency $y$ the Fourier integrand for $D_F(u)$ has one
factor $1-\e^{\ii y t_p}$ for each $p\mid u$. For
$f_y(p)=|1-\e^{\ii y t_p}|$ we have
\begin{equation}\label{eq:factorfreq}
   \sum_{p\le X}\frac{f_y(p)}p\le 2\log(2+|y|)+O(1)
\end{equation}
by splitting at $t_p=1/(2+|y|)$ and using Mertens' theorem
with $f_y(p)\le\min(2,|y|t_p)$.

For smooth functions $F,W$ of compact support in $(-\infty,\gamma)$
and $(-\infty,\theta)$ respectively, we claim that
\begin{equation}\label{eq:twotests}
 \frac L X\sum_n r(n) Z(d)D_F(u)=o(1),\qquad
 \frac L X\sum_n r(n) \mu(n)P(d)D_W(u)=o(1).
\end{equation}
We first explain when the size restrictions in \eqref{eq:good}
may be removed. In either sum a factor depending on $d$ of
modulus $\ll6^{\om(d)}$ is permissible in place of $Z$ or $P$.
Below $X/L^{1000}$ the trivial bound
$12^{\om(n)}\le\tau_{12}(n)$ suffices. For $\om(d)>N$ use
$6^{\om(d)}\le2^{-N}12^{\om(d)}$ and apply \eqref{eq:logmark}
to $n$ itself, with value $12$ at the primes of $\br$ and
$f_y(p)$ elsewhere. By \eqref{eq:factorfreq} and rapid decay
of the Fourier transforms the normalized contribution is
$\ll 2^{-N}\exp(12b)=o(1)$. Keeping the Fourier factors here
avoids a loss depending on $\log X$ when $b$ grows slowly.

In the first sum expand $Z(d)=\sum_{j\mid d}b_j$ by inversion.
By \eqref{eq:binexp}, $|P(d)|\ll4^{\om(d)}$, so
$|b_j|\ll5^{\om(j)}$. Keep only $\om(j)\le N$, which is exact
on \eqref{eq:good}. The truncated sum is $\ll6^{\om(d)}$.
We can therefore remove the size restrictions. For all $n$ take
$d=(n,R)$
and use $\sum_{e\mid n,\,(e,R)=1}\mu(e)F(t_e)$ in place of
$D_F(u)$. Impose squarefreeness by expanding
$\mu^2(n)=\sum_{l^2\mid n}\mu(l)$. The terms with
$l>L^{1000}$ have total absolute value before normalization
\begin{equation*}
 \ll_F\sum_{\substack{n\le X\\\exists\,l>L^{1000},\ l^2\mid n}}
                \tau(n)^4
 \ll X L^{-500}(1+L)^{255/2}=o(X/L),
\end{equation*}
by Cauchy's inequality, since at most $O(XL^{-1000})$ integers
occur and $\sum_{n\le X}\tau(n)^8\le X(1+L)^{255}$.
For the other terms the least common multiple $v=[je,l^2]$ is at most
$X^\sigma$ for some fixed $\sigma<\gamma$ since $j\le X^{N/b^4}$.
Its coefficient is $O_F(\tau(v)^6)$ by counting $j,e,l$ among
divisors of $v$ and using $5^{\om(j)}\le\tau(v)^3$.
The ordinary estimate now applies.

In the signed sum remove the size restrictions and discard
the terms of $D_W(u)$ with $\om_\Q(e)>J_0$. Write
$\mathcal S=\Q\setminus\br$. Before integration against
$\wh W(y)/(2\pi)$ the omitted sum has modulus at most
\begin{equation*}
       2^{-J_0}4^{\om_{\mathcal S}(u)}
             \prod_{\substack{p\mid u\\p\notin\Q}}f_y(p).
\end{equation*}
In fact the primes outside $\Q$ give the full product and the
remaining subsets are bounded by weighting each selected prime
by two. Small $n$ may again be discarded trivially. If
$\om(d)\le N$, apply \eqref{eq:logmark} to $u$ with value four
on $\mathcal S$ and $f_y(p)$ outside $\Q$. Since
$\sum_{p\in\mathcal S}1/p\le4\log b+O(1)$, integration and
\eqref{eq:polycost} bound the error by $O_W(2^{-J_0}b^{16})$.
If $\om(d)>N$, apply the estimate to $n$ with value $12$
on $\br$ as before, giving $O_W(2^{-N}\exp(12b)b^{16})$.
Both errors tend to zero.

Expand $P(d)$ by \eqref{eq:binexp}. Each modulus $je$ occurs
only once since $j\mid R$ and $(e,R)=1$. It has
$c(je)\le K_0+J_0=K$ and $je\le X^\sigma$ for some fixed
$\sigma<\theta$, since $\om(j)\le K_0/c_0=O(b)$ and
$j\le X^{O(b^{-3})}$. Its coefficient is $O_W(\omega_0(je))$.
Thus \eqref{eq:sign} for $r$ proves \eqref{eq:twotests}.

\section{Complementary divisors}\label{sec:complement}

We use \eqref{eq:twotests} on opposite sides of $X^{1-\theta}$.
Two consequences of Fourier inversion will be useful.
For any fixed $F\in C_c^\infty(\R)$, the sum
\begin{equation}\label{eq:fourierweight}
 \frac L X\sum_n |P(d)|\,|D_F(u)|
\end{equation}
over \eqref{eq:good} is bounded. It tends to zero if $F$ in
the summand is replaced by $F(\cdot+1-t_u)-F$. Also the upper
limit of the part with some $p\mid u$, $p\le X^\xi$, tends to
zero as $\xi\downarrow0$.

In fact \eqref{eq:logmark} with $f_y$,
\eqref{eq:factorfreq} and \eqref{eq:polycost} give an integrable majorant
$\ll(2+|y|)^2|\wh F(y)|$. The translation introduces a factor
$\e^{\ii y(1-t_u)}-1=o(1)$ for fixed $y$. To restrict to a small
prime factor, sum first over $u/p$ in \eqref{eq:logmark}, with
$d$ replaced by $dp$. Since $u\ge\sqrt X$ and $\xi<1/4$,
this gives the additional factor
$\sum_{p\le X^\xi} f_y(p)/p\ll |y|\xi$. This proves all three assertions.

Put $\gamma_0=1-\theta\le\gamma$.
Choose a smooth function $\chi$ with $0\le\chi\le1$, vanishing on
$(-\infty,1]$ and equal to one on $[2,\infty)$. Take
$0<h<\min(\gamma_0,\theta)/8$. For $u\ge0$ put
\begin{equation*}
 F(u)=(\gamma_0-u)\chi((\gamma_0-u)/h),\quad
 W(u)=(\theta-u)\chi((\theta-u)/h).
\end{equation*}
Extend both smoothly with compact support on the line.
On $0\le u\le1$ we have
$F(u)-W(1-u)=\gamma_0-u+G_h(u)$ where
\begin{equation*}
 G_h(u)=(u-\gamma_0)\big(1-\chi(|u-\gamma_0|/h)\big).
\end{equation*}
The latter formula defines $G_h$ globally. For a related use of
complementary divisors see Aquila~\cite[(6)]{Aq}.
For a squarefree integer $u>1$, complementary divisors give
\begin{equation*}
 D_F(u)-\mu(u)D_{W(\cdot+1-t_u)}(u)
                  =\vd(u)/L+D_{G_h}(u).
\end{equation*}
Here $\vd(u)$ is $\log u$ for prime $u$ and zero otherwise.
We used $-\sum_{e\mid u}\mu(e)\log e=\vd(u)$.
Multiply by $r(n)Z(d)$ and sum over
\eqref{eq:good}. Since $Z(d)\mu(u)=\mu(n)P(d)$, the translation
estimate and \eqref{eq:twotests} give
\begin{equation}\label{eq:primecompare}
 \left|\frac1X\sum_n r(n)Z(d)\vd(u)\right|
 \le\max(1,D)\frac L X\sum_n |P(d)|\,|D_{G_h}(u)|+o_h(1).
\end{equation}

We show that the upper limit of the right side is
$O(h^{3/2-\sqrt2})$. For central divisor sums in the Goldbach
problem see Wakid~\cite[Proposition~4.1 and Lemma~5.1(b)]{Wakid}
and, for fractional moments with a sharp cutoff,
Aquila~\cite{AqMobi}. We give the details of the mean square
estimate since we have removed the small primes.

For a list $T=(t_1,\ldots,t_k)$ put
$\Delta_T=\prod_{i=1}^k(1-\mathcal S_{t_i})$, where
$\mathcal S_t G(x)=G(x+t)$. For the list of $t_p$ with $p\mid u$
we have $D_{G_h}(u)=\Delta_TG_h(0)$. Give the simplex
$\sum t_i=1$, $t_i>0$, the measure
\begin{equation}\label{eq:measurek}
 \dd\nu_k=\frac{\dd t_1\cdots\dd t_{k-1}}{k!\,t_1\cdots t_k},
\end{equation}
with unit mass at one when $k=1$. Fix $0<\xi<1/4$. Restrict
\eqref{eq:good} further to $t_p>\xi$ for every $p\mid u$.
For each $d\mid R$ with $\om(d)\le N$ and each $1\le k\le 1/\xi$
the sum over the remaining $u$ satisfies uniformly
\begin{equation*}
 \frac L X\sum_{\om(u)=k}|D_{G_h}(u)|
 \le\frac1d\left(\int_{t_i\ge\xi}|\Delta_TG_h(0)|\dd\nu_k
                     +o_{h,\xi}(1)\right).
\end{equation*}
To see this, order the primes in all $k!$ ways. If $v$ is the
product of the first $k-1$, the last prime has logarithm to
base $X$ equal to $1-\sum_{i<k}t_i+o(1)$ by \eqref{eq:good}.
The prime number theorem bounds its count by
$(1+o(1))X/(dvL(1-\sum_{i<k}t_i))$ whenever $X/(dv)\ge X^\xi$.
Use uniform continuity in the last coordinate, then Mertens'
theorem for the reciprocal sums over the first $k-1$ primes.
The boundary of the truncated simplex has measure zero for $k\ge2$.

Sum over $d$ by \eqref{eq:polycost} and let $\xi\downarrow0$,
using the small prime estimate for \eqref{eq:fourierweight}.
It remains to bound $\sum_{k\ge1}\int|\Delta_TG_h(0)|\dd\nu_k$.
Put $H_h(x)=G_h(x)/(x(1-x))$ on the support of $G_h$ and zero
elsewhere. Multiplying by the sums of the selected and unselected
coordinates gives
\begin{equation*}
 \Delta_TG_h(0)
   =-\sum_{i\ne j} t_i t_j\,
          \left[\prod_{r\ne i,j}(1-\mathcal S_{t_r})H_h\right](t_i).
\end{equation*}
The two marked factors cancel their respective denominators in
$\nu_k$ and the $k(k-1)$ choices leave a factor $1/(k-2)!$.
Dropping the constraint on the remaining coordinates and extending
the $t_i$ integral to $[0,1]$ bounds the sum by
\begin{equation}\label{eq:absdiff}
 \int\int_0^1|\Delta_U H_h(v)|\dd v\,\dd\Pi(U),\qquad
 \dd\Pi(U)=\frac1{n!}\prod_{i=1}^n\frac{\dd u_i}{u_i},\quad
             U\in(0,1]^n,\quad n\ge0 .
\end{equation}
The $n=0$ mass is one. We decompose $H_h$ by Fourier inversion
into the piece $|y|\le1/h$ and the pieces
$2^{l-1}/h<|y|\le2^l/h$ for $l\ge1$.
For the piece indexed by $l\ge0$ set
$\rho_l=h/2^l$ and use Cauchy's inequality in \eqref{eq:absdiff}
with product weight $\prod_{i=1}^n w_{\rho_l}(u_i)$,
$w_{\rho_l}(u)=\sqrt2\min(1,u/\rho_l)$.
The squared first factor is
\begin{equation*}
 \exp\left(\int_0^1 w_{\rho_l}(u)\frac{\dd u}u\right)
 \ll \rho_l^{-\sqrt2}.
\end{equation*}
By Plancherel on the whole line the squared second factor is at most
\begin{equation*}
 \frac1{2\pi}\int_{|y|\ \mathrm{in\ piece}\ l} |\widehat H_h(y)|^2
     \exp\left(\int_0^1\frac{2(1-\cos(yu))}{w_{\rho_l}(u)}
                      \frac{\dd u}{u}\right)\dd y .
\end{equation*}
The contribution from $u<\rho_l$ to the exponent is $O(1)$,
since $|y|\le1/\rho_l$ and $2(1-\cos(yu))\le y^2u^2$.
On $u\ge \rho_l$ it is at most $\sqrt2\log(1/\rho_l)+O(1)$, by the
boundedness below of $\int_v^V\cos t\,\dd t/t$ for $0<v<V$.
The $L^2$ norm of $\widehat H_h$ on this piece is
$O(h^{3/2}2^{-3l})$ by Plancherel, since rescaling gives
$\|H_h\|_2\ll h^{3/2}$ and $\|H_h^{(3)}\|_2\ll h^{-3/2}$. The triangle
inequality gives for \eqref{eq:absdiff} the bound
\begin{equation*}
 \ll\sum_{l\ge0}(2^l/h)^{\sqrt2}h^{3/2}2^{-3l}\ll h^{3/2-\sqrt2}.
\end{equation*}
The decomposition is justified by absolute Fourier convergence for
each fixed list and then the summable bound just obtained.

Letting $h\downarrow0$ in \eqref{eq:primecompare} now gives
$\sum_n r(n)Z(d)\vd(u)=o(X)$. The part with $d=1$ is
$\sum_{p\le X}a_p\log p-X+o(X)$ by the prime number theorem.
For each $d>1$ in \eqref{eq:good} the sum of $\vd(u)$ is at most
$(1+o(1))X/d$ uniformly. Since $-1\le r(n)\le D$,
\begin{equation*}
      r(n)Z(d)\le\ell_D(Z(d)),\qquad
      -r(n)Z(d)\le D\ell_{1/D}(Z(d)).
\end{equation*}
Use the first inequality with $E=D$ in \eqref{eq:polycost} and
the second with $E=1/D$. Letting $\epsilon\downarrow0$ gives the
two bounds in Theorem~\ref{th:recover}.

\section{Examples on the integers}\label{sec:asymsharp}

We construct the examples in Theorem~\ref{th:recover}.
For $\gamma<1/2$ we may use $\gamma=1/2$, since the signed
estimates hold for every $\sigma<1$. To vary $D$ we need a
function equal to one on primes and strictly smaller in modulus
on composites, with negligible ordinary divisor sums. We first
construct it on the large prime factors. For the signed sums
we then cancel logarithmic moments on the small primes.

\subsection{Weights on prime factors of positive logarithmic size}

On $\Delta_k=\{x_i>0:\sum_{i=1}^k x_i=1\}$ use the measure
$\dd\nu_k$ in \eqref{eq:measurek}. We adapt the construction of
Aquila~\cite[Sections~8--9]{Aq} by grouping a fixed number of
labels into pairs and singletons with signed weights.

\begin{lemma}\label{lem:pieces}
For $1/2\le\gamma<1$ there are $\eta>0$ and real symmetric smooth
functions $V_k$ of compact support in $\Delta_k$, only finitely many
nonzero, with
\begin{equation*}
                V_1=1,\qquad |V_k|\le(1+\eta)^{-1}
                                               \quad(k\ge2).
\end{equation*}
For $l\ge0$, $x_i>0$ and $\sum_{i\le l}x_i\le\gamma$ we have
\begin{equation}\label{eq:Vrows}
 \sum_{j\ge1}\frac1{j!}\int_{\sum y_i=1-\sum x_i}
          V_{l+j}(x,y)\frac{\dd y_1\cdots\dd y_{j-1}}{y_1\cdots y_j}=0
\end{equation}
with all $y_i$ positive. Derivatives of order $h$ in coordinates
on the simplex can be bounded by $C_\gamma^{h+1}(h!)^2$. One can take
$\eta=\exp(-C/(1-\gamma))$ for an absolute constant $C$, and
$\eta=3/20$ when $\gamma=1/2$.
\end{lemma}

\begin{proof}
Write $\delta=1-\gamma$. Start with a smooth signed density of
$m$ labelled lengths of sum one, each less than $\delta$.
Take a uniform permutation of the labels. Add the lengths in each
cycle, order the $k$ resulting sums at random and multiply by
$(-1)^{k-1}$. The resulting density relative to $\nu_k$ satisfies
\eqref{eq:Vrows}. Distinguish $l$ cycles in order and
condition on their labels and arrangement. At observed mass at
most $\gamma$ there remain at least two labels. The remaining
permutation is uniform and has equally many possibilities of either
sign. In the integral for the distinguished cycles the $k!/(k-l)!$
choices cancel the $k!$ in $\nu_k$ apart from the factor $1/j!$.
The common factor $\prod_{i\le l}1/x_i$ can be cancelled.
This proves the identity first in integrals and then pointwise
by continuity.

First take $m!$ times the measure $\dd x_1\cdots\dd x_{m-1}$
on $\Delta_m$, for the
moment allowing all lengths. The density obtained on $\Delta_k$,
apart from $(-1)^{k-1}$, is
\begin{equation}\label{eq:occ}
             \sum_{\substack{r_1+\cdots+r_k=m\\r_i\ge1}}
                        m!\prod_{i=1}^k\frac{x_i^{r_i}}{r_i!}.
\end{equation}
The probability of $r_i$ labels in the $i$th cycle for
$1\le i\le k$ is $1/(k!\prod r_i)$, by counting permutations.
Integrating the density on the fibers gives the volume
$\prod x_i^{r_i-1}/(r_i-1)!$, which proves \eqref{eq:occ}.
This is the probability that $m$ independent throws with box
probabilities $x_i$ fill every box. In particular it is at most
one and is one when $k=1$.

Restrict the original density by a smooth cutoff between zero
and one supported on a compact subset where all lengths are less
than $\delta$. Write $V_k^0$ for the resulting signed densities.
Then $0\le(-1)^{k-1}V_k^0\le1$, and the upper bound can be
approached uniformly on any finite collection of compact subsets
of the open simplices, including $\Delta_1$. To see this, throw
$m$ independent points on circles of lengths $x_i$. Conditional
on $r_i>0$ points on each circle, the gaps measured from a randomly
chosen point on each are uniform on the corresponding simplices
of total $x_i$. This follows by rotation and ordering the other
points. Thus the cutoff is averaged over these gaps in
\eqref{eq:occ}. If $x_i\ge a>0$, the probability of an empty
circle is at most $k(1-a)^m$. The probability of a gap exceeding
$\delta/2$ is at most $m(1-\delta/2)^{m-1}$, by marking its start,
and that of a gap below $\rho<a$ is at most $m^2\rho$.
Take $m$ large and then a cutoff equal to one when all lengths
lie in $[\rho,\delta/2]$, with $\rho$ small.

We now give a correction which adds one at $k=1$, vanishes at
$k=2$ and has sign opposite to $V_k^0$ for $k\ge3$. Choose
$N$ and $a>0$ so that on a proportion greater than $a$ of
$\Delta_N$ the sum of any two lengths is less than $\delta$.
Take exchangeable lengths with smooth probability density
supported on a compact subset of this region and bounded by
$(N-1)!/a$. This is possible by approximation from below.

For each composition $a_1+\cdots+a_m=N$ into ones and twos,
add the first $a_1$ lengths, the next $a_2$, and so on to form
$m$ labels. Their lengths are less than $\delta$. Apply the
signed permutation construction, giving this composition weight
$u_{a_1}\cdots u_{a_m}$. Denote the sum of the resulting
densities by $F_k(u_1,u_2)$. We claim that
\begin{equation}\label{eq:cyclesum}
                   F_k(2,-1)=2^k F_k(1,0).
\end{equation}
For a cycle $C$ call $\sum_{i\in C} a_i$ its integer size.
By exchangeability the conditional law of the real lengths of
the ordered cycles depends only on their integer sizes
$\lambda_1,\ldots,\lambda_k$. The coefficient of this law is
\begin{equation*}
 \frac{(-1)^{k-1}}{k!}\prod_{i=1}^k
      \left([z^{\lambda_i}]\log\frac1{1-u_1 z-u_2 z^2}\right).
\end{equation*}
For a cycle of $r$ labels the sum over their sizes gives
$(u_1 z+u_2 z^2)^r/r$, using the probability in the proof of
\eqref{eq:occ}. Summing over $r$ gives the logarithm.
Now $1-2z+z^2=(1-z)^2$, which proves \eqref{eq:cyclesum}.

Put
\begin{equation*}
 V_k^1=N(2 F_k(1,0)-\tfrac12 F_k(2,-1))
             =N(2-2^{k-1})F_k(1,0).
\end{equation*}
As the probability of one cycle of $N$ labels is $1/N$, this
gives $V_1^1=1$. It has the other two properties claimed above.

The probability in \eqref{eq:occ} is greatest when the box
probabilities are equal. Replacing two probabilities by
their mean can only increase it, by conditioning on the number
of throws in those two boxes. Hence by \eqref{eq:occ} and
inclusion and exclusion, for $k\ge3$,
\begin{equation*}
   |V_k^1|\le M_N/a,\qquad
   M_N=\max_{3\le k\le N}(2^{k-1}-2)
                   \sum_{j=0}^k(-1)^j\binom kj(1-j/k)^N .
\end{equation*}
Take $0<\eta<\epsilon<2a/M_N$. We have
\begin{equation*}
              |V_k^0+\epsilon V_k^1|\le1\qquad(k\ge2)
\end{equation*}
provided $(-1)^{k-1}V_k^0$ is sufficiently close to one on the
support of $V_k^1$, by the opposite signs. We may also ensure
$V_1^0+\epsilon>1+\eta$. Division by $V_1^0+\epsilon$ now gives
the required functions.

For $N=\lceil5/\delta\rceil$ one can take $a=C_0^{-N}$ with
$C_0$ absolute. Requiring all partial sums of $N x_i-1$ to lie
in $[-1/8,1/8]$ gives a region of volume $(4N)^{1-N}$ in which
each length is at most $5/(4N)$. This proves the general estimate
since $M_N\le2^N$.

For $\delta=1/2$ take $N=9$. The maximum in $M_9$ occurs at
$k=5$ and is $2335536/390625<6$. The proportion of the simplex
with all pair sums below $1/2$ is
\begin{align*}
 &\sum_{j=0}^3(-1)^j\binom9j(1-j/4)^8\\
 &\quad+72\int_{1/4}^{1/2}\sum_{j=0}^8(-1)^j\binom8j
                     (1-x-j(1/2-x))_+^7\dd x
                  =\frac{65729}{143360}>\frac9{20}.
\end{align*}
The first sum counts the region with all lengths at most $1/4$.
In the integral $x$ is the unique length above $1/4$ and
inclusion and exclusion restricts the other eight to $1/2-x$.
Taking $a=9/20$ gives $\eta=3/20$.

All cutoffs may be formed by integrating normalized translates
and dilates of $\exp(-1/t-1/(1-t))$ on $0<t<1$, extended by
zero elsewhere. Cauchy's estimate at radius $\min(t,1-t)/4$
gives the asserted derivative bounds. They persist under
the finite products, linear substitutions and integrations over
bounded sets used here, extending by zero before integrating
on the fibers. This completes the proof.
\end{proof}

\subsection{Additional logarithmic moments}

Put $H=\lceil b\rceil$. We use two disjoint subsets $I,E$ of
$\Q$ with $\exp(2b^2)<q\le X^{b^{-30}}$ throughout. The set $I$
will have reciprocal sum $b-o(b^{1/3})$. The primes in $E$ serve
only to correct moments. Write $\mathcal E$ for the squarefree
products of at most $b^2$ primes in $I\cup E$, including one.
Thus $t_d\le b^{-28}$ on $\mathcal E$.

\begin{lemma}\label{lem:logcorr}
One can choose $I,E$ so that for any fixed $D>0$ there are real
numbers $C(d)$ on $\mathcal E$ with
\begin{equation*}
        -D\le C(d)\le1,\qquad C(1)\longrightarrow\B_D(s)
\end{equation*}
and, uniformly for $0\le j\le H$,
\begin{equation}\label{eq:logcorr}
 \sum_{\substack{l\in\mathcal E\\c(l)\le K}}
 \left|\sum_{\substack{d\in\mathcal E\\ l\mid d}}
         \frac{\mu(d)C(d)}d\,t_d^j\right|
                   \ll\exp(-b^2/2).
\end{equation}
Here $t_d^0=1$. For $s<s_D$ one can take $C(1)=1$ exactly.
\end{lemma}

\begin{proof}
We shall slightly reduce the costs on $I$, obtaining
$c_0/2\le c'_q\le c_q$. We need coefficients $a_{qr}$,
$q\in I$, $r\in E$, zero unless $c_r\ge c'_q$, such that
\begin{equation}\label{eq:aux}
 |a_{qr}|\le b^{-50}/(qr),\qquad
 \frac{\e^{z t_q}}{q+\e^{z t_q}}-\frac1{q+1}
        -\sum_{r\in E}a_{qr}(\e^{z t_r}-1)=O(z^{H+1})
                                              \quad(z\to0).
\end{equation}
The point is that we have no information on the spacing of
the primes of $\Q$. We shall use the fact that stretching the
gaps on a logarithmic scale can only help in extrapolation at zero.

Let $\Q_j$ consist of the primes of $\Q$ in the indicated range
with $c_q\ge j/H$, $1\le j\le H$. Do the following for each $j$,
making identical choices for identical sets. If $\sum_{q\in\Q_j}1/q
\le100\log b$, put $I_j=\varnothing$ and choose no groups.
Otherwise take $H$ groups $E_{j,i}$ among the largest primes of
$\Q_j$, with gaps, such that for every $r_i\in E_{j,i}$ we have
\begin{equation*}
 \sum_{r\in E_{j,i}}1/r\ge b^{-4},\qquad
 \frac{t_{r_{i+1}}}{t_{r_i}}\ge\frac{x_{i+1}}{x_i},
  \qquad x_i=i^2.
\end{equation*}
Retain a set $I_j$ of smaller primes with
$t_q\le b^{-80}t_{r_1}$, losing only $O(\log b)$ in reciprocal
sum from $\Q_j$.
Take the groups backwards, stopping at reciprocal sum
$b^{-4}$ in each and skipping primes of reciprocal sum at least
$\log(x_{i+1}/x_i)+1/b$ between consecutive groups. Skip a
further $81\log b$ before retaining the rest. The overshoot at
each step is at most $\exp(-2b^2)$. For primes $u<v$ in the range,
\begin{equation*}
             \sum_{u<p<v}\frac1p=\log(t_v/t_u)+O(b^{-2}).
\end{equation*}
Since $\log(x_H/x_1)=2\log H+O(1)$ this proves the assertions.

Let $E$ be the union of all the chosen groups and
$I=(\bigcup_j I_j)\setminus E$. Then $\sum_{r\in E}1/r\ll
H^2 b^{-4}$ and $\sum_{q\in I}1/q=b+O(\log b)$ by the estimate
for $I_1$ and Mertens' theorem. For $q\in I$ put
$c'_q=\max\{j/H:q\in I_j\}$. We have $c'_q\ge c_0/2$ since the
sets $\Q_j$ agree up to $j=\lfloor c_0H\rfloor$. Further
\begin{equation*}
      \sum_{q\in I}\frac{c_q-c'_q}q
      \le\frac bH+\frac1H\sum_{j=1}^H\sum_{q\in\Q_j\setminus I_j}
                    \frac1q\ll\log b.
\end{equation*}
Every threshold strictly above $c'_q$ and at most $c_q$
is counted on the right. This averaging allows arbitrary costs.

For each $q\in I$ use the groups for $j=Hc'_q$.
Choose one $r_i$ per group independently with probability
proportional to $1/r_i$. Put $y_i=t_{r_i}$. For interpolation at
$0,y_1,\ldots,y_H$ the polynomial for the $i$th nonzero node is
\begin{equation*}
        L_i(t)=\frac{t}{y_i}\prod_{j\ne i}\frac{t-y_j}{y_i-y_j}.
\end{equation*}
The ratios of consecutive nodes give
\begin{equation*}
 \prod_{j\ne i}\frac{y_j}{|y_i-y_j|}
 \le\prod_{j\ne i}\frac{x_j}{|x_i-x_j|}
  =\frac{2(H!)^2}{(H-i)!(H+i)!}\le2.
\end{equation*}
Here we used $|i^2-j^2|=|i-j|(i+j)$. Since
$t_q/y_j\le b^{-80}$ for each $j$, we obtain
$|L_i(m t_q)|\ll m b^{-80}\exp(Hm b^{-80})$ for $m\ge1$.
For each choice of the nodes assign $r_i$ the coefficient
\begin{equation*}
                \sum_{m\ge1}(-1)^{m-1}q^{-m}L_i(m t_q)
                            \ll b^{-80}/q
\end{equation*}
in absolute value. Interpolating $t^j$, $1\le j\le H$, and
expanding the fraction in \eqref{eq:aux} proves the required
moment identities. Average the coefficients over the choices,
using zero off the chosen nodes. Since the probability of choosing
$r$ is at most $b^4/r$, we obtain \eqref{eq:aux}.

Use Section~\ref{sec:reverse} on $I$ with probabilities
$p_q=1/(q+1)$ and sizes $c'_q$. The two cumulants in \eqref{eq:mw}
are $m_\Q+O(\log b)$ and $W_\Q+O(\log b)$.
For fixed $s'>s$ write $U$ for the multilinear extension of
$Z$ from \eqref{eq:allpass}. Its expansion in
$\prod_{q\in S}(x_q-p_q)$ contains only terms with
$\sum_{q\in S}c'_q>K$ by \eqref{eq:cancel} and orthogonality.
For $T\subseteq I$ write $\ind_T$ for the corresponding vertex.
We have $U(0)=\B_D(s')+o(1)$ and
\begin{equation}\label{eq:smallcap}
      -D-o(1)\le(-1)^{|T|}U(\ind_T)\le1+o(1).
\end{equation}

Let $\mathbf z=(z_p)_{p\in I\cup E}$ and write
$\mathbf z^d=\prod_{p\in I\cup E} z_p^{v_p(d)}$, where $v_p(d)$
is the exponent of $p$ in $d$. With
$h_q(\mathbf z)=\sum_{r\in E}a_{qr}(z_r-1)$ form
\begin{equation}\label{eq:correctpoly}
 \prod_{q\in I}(1+z_q/q)\,
 U\left(\left(\frac{z_q}{q+z_q}-h_q(\mathbf z)\right)_{q\in I}\right)
                    =\sum_d \frac{u(d)}d\,\mathbf z^d .
\end{equation}
This is a polynomial by multilinearity. Apply
$\prod_{p\mid l}z_p\partial_{z_p}$ for $l\in\mathcal E$ with
$c(l)\le K$ and set
$z_p=\e^{zt_p}$. Each derivative hitting a centered factor
indexed by $q$ costs at least $c'_q$, even if it falls on $h_q$.
Thus in every term at least one centered factor of $U$ remains
undifferentiated. By \eqref{eq:aux} the result
vanishes through order $H$. Thus
\begin{equation*}
       \sum_d\frac{u(d)}d\,t_d^j\prod_{p\mid l}v_p(d)=0
                                  \qquad(0\le j\le H).
\end{equation*}

We check the size of the resulting coefficients. For $T\subseteq I$
the coefficient of $\prod_{q\in T}z_q$ in \eqref{eq:correctpoly},
regarded as a polynomial in the remaining variables on $E$, is
\begin{equation*}
       \left(\prod_{q\in T}q^{-1}\right) U(\ind_T-h).
\end{equation*}
This follows by taking the two coefficients in each variable of $I$.
Mixed differences of order $k$ of $U$ on the cube are $O_D(2^k)$
by \eqref{eq:smallcap}. Hence $U(\ind_T-h)-U(\ind_T)$ is bounded
coefficient by coefficient in absolute value by a constant times
\begin{equation*}
 \exp\left(2\sum_{q\in I,\,r\in E}|a_{qr}|(1+z_r)\right)-1
 \ \preccurlyeq\
 \exp\left(b^{-48}\sum_{r\in E}(1+z_r)/r\right)-1 ,
\end{equation*}
where the symbol denotes this comparison of coefficients.
Thus $u(d)=U(\ind_T)+O_D(b^{-47})$ for $d=\prod_{q\in T}q$,
and $u(d)=O_D(b^{-47})$ whenever $d$ contains any prime of $E$,
including repeated factors.

We may now discard repeated factors and all terms with more than
$b^2$ factors at a total cost $\ll\exp(-b^2/2)$ in \eqref{eq:logcorr}.
Summing the multiplicities over squarefree $l$ costs
$\tau(d)\le2^{\Omega(d)}$ where $\Omega$ counts factors with
multiplicity. Also $t_d^j\le H!\e^{\Omega(d)}$.
The sum of $16^{\Omega(d)}/d$ on integers supported by $I\cup E$
is $\exp(O(b))$ by the Euler product, and the part with a repeated
factor has the additional saving $\ll\sum_{p>\exp(2b^2)}p^{-2}$.
For $\Omega(d)>b^2$ use $(2\e/16)^{b^2}$.

On $\mathcal E$ put $C(d)=\mu(d)u(d)$. A common factor
tending to one enforces the bounds in the lemma. Letting
$s'\downarrow s$ sufficiently slowly gives the asserted limit.

For the exact assertion fix $s<s'<s_D$. If $T\ne\varnothing$,
then $\rho_T\gg b^{-1/3}$ since $c'_q\ge c_0/2$,
$\max_{q\in I}p_q=o(1)$ and $r\asymp b^{1/3}$.
Thus \eqref{eq:strict} gives, for some $c>0$,
\begin{equation*}
 -D+c\le(-1)^{|T|}U(\ind_T)\le U(0)-c b^{-1/3}.
\end{equation*}
The errors $O_D(b^{-47})$ in $u(d)$ and $u(1)$ preserve this
gap. Terms involving a prime of $E$ are themselves $O_D(b^{-47})$.
Since $u(1)\to1$, we may take $C(d)=\mu(d)u(d)/u(1)$,
which lies in $[-D,1]$ and gives $C(1)=1$.
\end{proof}

\subsection{Passage to integers}

\begin{proof}[Construction for Theorem~\ref{th:recover}]
First suppose $1/2\le\gamma<1$. In Lemma~\ref{lem:pieces} we may take
$\eta=\eta_\gamma$, with $C_1$ sufficiently large. For squarefree
$u>1$ with prime factors $p_1,\ldots,p_k$ put
\begin{equation*}
 V(u)=V_k\left(\frac{\log p_1}{\log u},\ldots,
                        \frac{\log p_k}{\log u}\right)
\end{equation*}
and put $V=0$ otherwise. Let $C$ be as in Lemma~\ref{lem:logcorr}.
For the other endpoint replace $C$ by $-D$ times the corresponding
function for $1/D$. In either case $-D\le C\le1$.
For $\sqrt X<m\le X$ use
\begin{equation*}
                 a_m=1-\sum_{\substack{d\in\mathcal E\\d\mid m}}
                                           C(d)V(m/d).
\end{equation*}
For $m\le\sqrt X$ put $a_m=1$ on composites and $a_m=0$
otherwise. By compact support the prime factors of $u=m/d$
in every nonzero term exceed $X^\beta$ for some fixed $\beta>0$.
Thus there is at most one such term, since $d\le X^{b^{-28}}$.
For a composite $u$ we have
$|V(u)|\le\min(D,1/D)$, so $0\le a\le1+D$.
The same bounds hold if $u$ is prime. Also
$P_X(a)=1-C(1)+o(1)$ and the prescribed zeros are exact.

Fix $\sigma<\gamma$ for the ordinary sums or $\sigma<1$ for the
signed sums. For the constant weight one we use the error $O(1)$
in counting multiples and \eqref{eq:multmu}. Since the weights
are bounded and $\sum_{d\le X}\tau(d)^J/d\ll_J L^{O_J(1)}$,
we may omit $m<X/L^{R_0}$ with any prescribed logarithmic
saving by taking $R_0$ sufficiently large. Let $X/L^{R_0}\le Y\le X$.
A modulus contributing to the perturbation factors uniquely as
$le$, with $l\in\mathcal E$, $l\mid d$, and $e\mid u$ a
squarefree product of primes exceeding $X^\beta$.
Write $e=p_1\cdots p_{\lambda'}$, where $\lambda'=\om(e)$.

For $\epsilon=0,1$ define
\begin{equation*}
 \Phi_{\lambda',\epsilon}(x)=
 \sum_{j\ge1}\frac{(-1)^{\epsilon(\lambda'+j)}}{j!}
      \int_{\sum y_i=1-\sum x_i}
       V_{\lambda'+j}(x,y)\frac{\dd y_1\cdots\dd y_{j-1}}{\prod y_i}.
\end{equation*}
These functions extend smoothly by zero beyond the simplex of
allowed $x$, with derivatives bounded as in Lemma~\ref{lem:pieces}.
Insert $y_j=1-\sum x_i-\sum_{i<j}y_i$ and extend the
integrand by zero, using the separation from all faces. For
$de\le X^{\sigma+o(1)}$, $d\in\mathcal E$, $e$ as above, we have
for each $H_1>0$
\begin{align}
 &\sum_{X/L^{R_0}\le du\le Y,\, e\mid u}
             \mu(u)^\epsilon V(u)\notag\\
 &\quad=\frac1e
     \int_{X/(d L^{R_0})}^{Y/d}
     \Phi_{\lambda',\epsilon}
               \left(\left(\frac{\log p_i}{\log y}\right)_{i\le\lambda'}\right)
                          \frac{\dd y}{\log y}
        +O_{H_1,R_0,\sigma}\left(\frac X{de L^{H_1}}\right).
                                                        \label{eq:pieceprime}
\end{align}

To verify \eqref{eq:pieceprime}, note that at least one prime of $u$
is unspecified since $de\le X^{\sigma+o(1)}$. Order the $j$ free
primes and divide by $j!$. One may first allow coincidences,
with the sign defined by the number of slots. Every
coincidence saves a fixed power of $X$ by the lower bound
$X^\beta$ on the primes, summing either the reciprocal squares
or the reciprocals of the prescribed primes. In the latter case
a specified prime repeated in a free slot divides $u/e$.
The number of orderings is bounded.

Replace each prime variable by integration against
$\dd v/\log v$ using the prime number theorem.
For fixed other primes the smooth weight
has bounded variation, since its derivative in $v$ is $O(1/(vL))$
on the retained range, apart from the two endpoints.
The total error from a saving of $L^{-H_2}$ in one prime variable
is $\ll X L^{-H_2}/(de)$, after increasing the initial saving
if necessary, since $\sum_{X^\beta<p\le X}1/p\ll_\beta1$.
In the resulting integral put $y=e v_1\cdots v_j$
and $y_i=\log v_i/\log y$ for $1\le i<j$. The measure becomes
\begin{equation*}
          \prod_{i=1}^j\frac{\dd v_i}{\log v_i}
           =\frac{\dd y}{e\log y}
               \frac{\dd y_1\cdots\dd y_{j-1}}{\prod_{i=1}^j y_i}.
\end{equation*}
This proves \eqref{eq:pieceprime}.

The errors in \eqref{eq:pieceprime} are summable since
$\sum_{l\mid d}\tau(le)^J\ll_{\beta,J}\tau(d)^{J+1}$,
$\sum_{d\in\mathcal E}\tau(d)^{J+1}/d\ll_J L^{O_J(1)}$ and
\begin{equation*}
 \sum_{\substack{e\le X^\sigma\\p\mid e\Rightarrow p>X^\beta}}\frac{\mu^2(e)}e
 \le\prod_{X^\beta<p\le X}(1+1/p)\ll_\beta1.
\end{equation*}
For $\epsilon=0$ the integral vanishes
by \eqref{eq:Vrows}, since $\log e/\log y\le\sigma+o(1)<\gamma$.
For $\epsilon=1$ the main term is $XG_e(t_d)/(de L)$, with
\begin{equation*}
 G_e(t)=\int_{L^{-R_0}}^{Y/X}
    \Phi_{\lambda',1}
       \left(\left(\frac{t_{p_i}}{1-t+t_v}\right)_{i\le\lambda'}\right)
                                  \frac{\dd v}{1-t+t_v}.
\end{equation*}
On $0\le t\le b^{-28}$ the denominator is at least $1/2$ and
$|G_e^{(j)}(t)|\le C^{j+1}(j!)^2$ uniformly. For instance the
Taylor coefficients of the inner rational functions about any
such $t$ are $O(2^{j+1})$. Substitution in the finite Taylor
formula for $\Phi_{\lambda',1}$ gives this derivative bound, since
the number of ordered compositions of $j$ is at most $2^j$.
For $H=\lceil b\rceil$ the Taylor polynomial of degree $H$ at zero
has error $\ll C^{H+2}(H+1)!\,b^{-28(H+1)}\ll\exp(-20b\log b)$
and coefficient sum $\exp(O(b\log b))$.
Thus the contribution of the remainder is within
\eqref{eq:caperror}, since $\sum_{d\in\mathcal E}\tau(d)^{J+1}/d=\exp(O_J(b))$ by the Euler product.

In the signed sum the remaining factor is $-\mu(d)C(d)$.
For each $e$ sum the polynomial against this factor divided
by $d$, over $l\mid d$. Even if $Y$ is chosen separately for
each $le$, we can bound each coefficient by the uniform
estimate above. Since $c(l)\le c(le)\le K$, the total after
division by $X/L$ is at most
\begin{equation*}
 \exp(O(b\log b))\,2^{JK/c_0}
  \sum_e\frac{\tau(e)^J}{e}\sum_{j=0}^H
  \sum_{\substack{l\in\mathcal E\\c(l)\le K}}
    \left|\sum_{\substack{d\in\mathcal E\\l\mid d}}
             \frac{\mu(d)C(d)}d t_d^j\right|
     \ll \exp(-b^2/3)
\end{equation*}
by \eqref{eq:logcorr}, since $e$ has a bounded number of prime
factors. This proves both estimates.

Every prime greater than $\sqrt X$ has weight $1-C(1)$.
This gives \eqref{eq:primeuniform} by the prime number theorem.
Convex combinations give all $\lambda$ in \eqref{eq:caprange}.
Round each $a_m$ independently to $0$ or $1+D$ with its mean
unchanged. A centered variable bounded in modulus by $R$ has
exponential moment at $t$ at most $\cosh(tR)\le\e^{t^2R^2/2}$.
Taking $R=1+D$ and at most $X/d$ terms gives a change
$O_D(L\sqrt{X/d})$ in each divisor sum except on a set of
probability $O(\e^{-cL^2})$. The prime sums cost an extra
factor $L$. There are $O(X^2)$ choices of modulus and endpoint,
so all these bounds hold simultaneously with positive probability.
The total cost with divisor weights is
$\ll X^{(1+\sigma)/2}L^{O_J(1)}$, negligible in
\eqref{eq:strong} and \eqref{eq:caperror}. The prime sums
still satisfy \eqref{eq:primeuniform} and all prescribed zeros
are preserved.

Finally for $\gamma=1$ and $D=1$ take $\gamma_j=1-1/j$ tending
to one sufficiently slowly. More explicitly, at step $j\ge3$
require the ordinary estimate at $\sigma=1-2/j$ and the signed
one at $\sigma=1-1/j$, both with divisor weight $\tau^j$ and
saving $L^{-j}$, with $\e^{-2b\log b}$ in place of
$\e^{-b\log b}$ in \eqref{eq:caperror}.
These bounds hold with constant one for sufficiently large $X$
by using $A=j+1$, since the exponential errors above are
$O_j(\exp(-10b\log b))$. Require
also errors less than $1/j$ in the normalized prime estimates.
Increasing the successive starting points of these ranges gives
all fixed parameters at once.
\end{proof}

\subsection{A single sequence}

Suppose $\Q=\Q_X$ is cut out by $q\le X$ from a fixed set of
primes with fixed costs. Write $m(Y),W(Y),b(Y)$ for the three
sums at $X=Y$. Fix $\lambda$ in \eqref{eq:caprange}.
For $D=1$ we can always take $\gamma=1$ in the construction.
For each sufficiently large power of two $Y$ take the weights
constructed above at $X=Y$ with
\begin{equation*}
 K_Y^*=\sup_{Y/2\le t\le Y^2}K(t)
       =2m(Y)+(s+o(1))W(Y)^{1/3}.
\end{equation*}
Each of the three sums varies by $O(1)$ throughout this interval
by Mertens' theorem. This proves the last equality.
Keep these weights on $Y/2<m\le Y$, setting the finitely many
initial terms to zero. If $s<s_D$ and $\lambda=0$, use the
construction vanishing at all primes on every block.

Fix $\sigma$ below $\gamma$ for the ordinary sums or below one
for the signed sums. Choose $1/2<\beta<1$ so that $\sigma/\beta$
is still below the corresponding exponent. The blocks with
$Y\le X^\beta$ cost $O_{D,J}(X^\beta L^{O_J(1)})$ in either
sum, by counting multiples and summing $\tau(d)^J/d$.
On each remaining block meeting $[1,X]$ we have
$Y/2\le X\le Y^2$, hence $K(X)\le K_Y^*$ and
$X^\sigma\le Y^{\sigma/\beta}<Y$. Every prime of a modulus
$d\le X^\sigma$ is at most both $X$ and $Y$, so its cost is
the same at the two endpoints. Hence all the required moduli
are allowed on this block. Take differences at the two endpoints
of its intersection with any $(0,Z]$, $Z\le X$, in \eqref{eq:strong} for the
ordinary sums and in \eqref{eq:caperror} for the signed sums.
On these blocks $\log Y\asymp L$ and $b(Y)=b(X)+O(1)$.
The construction gives \eqref{eq:caperror} on each block with
$\exp(-2b(Y)\log b(Y))$ in place of $\exp(-b(Y)\log b(Y))$,
as seen from the Taylor remainder and \eqref{eq:logcorr}.
This absorbs the bounded change in $b$. Summing over $Y\le2X$
gives \eqref{eq:strong} and \eqref{eq:caperror} for the single
sequence. Equation~\eqref{eq:primeuniform} follows by summing
the errors $o(Y)$, also uniformly in $Z$.
This completes the proof of Theorem~\ref{th:recover}.

\begin{proof}[Proof of Theorem~\ref{thm:flat}]
Take all primes with unit cost and $\theta=1/2$.
Then $m_\Q=W_\Q=b=\log\log X+O(1)$ and $\omega_0=1$.
The last term of \eqref{eq:caperror} saves every power of
$\log X$, so all the assertions follow from Theorem~\ref{th:recover}.
\end{proof}

\section*{AI methodology}

Generative AI was used to develop and check proofs, search the literature, verify references and
draft and revise the text.

\setlength{\bibsep}{2pt plus 1pt minus 1pt}


\begin{thebibliography}{10}

\bibitem{AqMobi}
Wren Aquila.
\newblock Fractional moments of the sharp M\"obius divisor sum on integers
and reflected primes.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2611.01098v1}{Hexagon 2611.01098v1}, 2026.

\bibitem{AqH}
Wren Aquila.
\newblock {Hooley}'s twisted cancellation below level {$4/15$} does not force
  primes.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2611.00798v1}{Hexagon
  2611.00798v1}, 2026.

\bibitem{Aq}
Wren Aquila.
\newblock The least cap for removing primes below the square-root twisted
  level.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2611.01251v1}{Hexagon
  2611.01251v1}, 2026.

\bibitem{Arzeno}
Leonardo Arzeno.
\newblock Improved unconditional exponents for the Goldbach and
shifted-prime Jacobsthal functions.
\newblock Preprint, version 2.1.0, 2026.
\newblock \href{https://doi.org/10.5281/zenodo.25453190}{doi 10.5281/zenodo.25453190}.

\bibitem{Blight}
Sara Elizabeth Blight.
\newblock {\em Refinements of Selberg's Sieve}.
\newblock PhD thesis, Rutgers University, 2010.
\newblock \href{https://doi.org/10.7282/T35T3KJ8}{doi 10.7282/T35T3KJ8}.

\bibitem{Bombieri}
Enrico Bombieri.
\newblock The asymptotic sieve.
\newblock {\em Mem. Accad. Naz. dei XL}, pages 243--269, 1976.
\newblock
  \href{https://media.accademiaxl.it/memorie/S5-VI-II-1975-1976/Bombieri243-269.pdf}{Accademia
  Nazionale delle Scienze}.

\bibitem{BradyModel}
Zarathustra Brady.
\newblock A model sifting problem of {Selberg}.
\newblock Manuscript.
\newblock \url{https://www.notzeb.com/selberg-toy.pdf}.

\bibitem{BradyIter}
Zarathustra Brady.
\newblock New upper and lower bound sifting iterations.
\newblock Manuscript.
\newblock \url{https://notzeb.com/sieve.pdf}.

\bibitem{Poisson}
Zarathustra Brady.
\newblock {Poisson} imitators and sieve theory.
\newblock Manuscript.
\newblock \url{https://notzeb.com/poisson-imitators.pdf}.

\bibitem{Brady}
Zarathustra~Elessar Brady.
\newblock {\em Sieves and Iteration Rules}.
\newblock PhD thesis, Stanford University, 2017.
\newblock \url{https://notzeb.com/phd-thesis.pdf}.

\bibitem{Chen}
Shiwei Chen.
\newblock Universal {Airy} critical law for large-dimensional sieves,
  extremal finite tables, and exponential-sum cutoffs: Resolving
  {Brady}'s conjecture 1.
\newblock Preprint, \href{https://hexagonmath.org/2612.05870v1}{Hexagon
  2612.05870v1}, 2026.

\bibitem{DHR}
H.~Diamond, H.~Halberstam, and H.-E. Richert.
\newblock Combinatorial sieves of dimension exceeding one.
\newblock {\em J. Number Theory}, 28(3):306--346, 1988.
\newblock \href{https://doi.org/10.1016/0022-314X(88)90046-7}{doi
  10.1016/0022-314X(88)90046-7}.

\bibitem{DH}
Harold~G. Diamond and H.~Halberstam.
\newblock {\em A Higher-Dimensional Sieve Method}, volume 177 of {\em Cambridge
  Tracts in Mathematics}.
\newblock Cambridge University Press, Cambridge, 2008.
\newblock With {Procedures for Computing Sieve Functions} by William F. Galway.
  \href{https://doi.org/10.1017/CBO9780511542909}{doi
  10.1017/CBO9780511542909}.

\bibitem{FordAsym}
Kevin Ford.
\newblock On {Bombieri}'s asymptotic sieve.
\newblock {\em Trans. Amer. Math. Soc.}, 357(4):1663--1674, 2005.
\newblock \href{https://doi.org/10.1090/S0002-9947-04-03579-2}{doi 10.1090/S0002-9947-04-03579-2}.

\bibitem{Ford}
Kevin Ford.
\newblock Sieve methods lecture notes.
\newblock University of Illinois (Spring term), 2023.
\newblock
  \href{https://ford126.web.illinois.edu/sieve2023.pdf}{\nolinkurl{ford126.web.illinois.edu/sieve2023.pdf}}.

\bibitem{FordMaynard}
Kevin Ford and James Maynard.
\newblock On the theory of prime-producing sieves.
\newblock Preprint, \href{https://arxiv.org/abs/2407.14368}{arXiv:2407.14368},
  2024.

\bibitem{Franze}
C.~S. Franze.
\newblock Sifting limits for the $\Lambda^2\Lambda^-$ sieve.
\newblock {\em J. Number Theory}, 131(10):1962--1982, 2011.
\newblock \href{https://doi.org/10.1016/j.jnt.2011.04.008}{doi 10.1016/j.jnt.2011.04.008}.

\bibitem{Iwaniec}
Henryk Iwaniec.
\newblock On the problem of Jacobsthal.
\newblock {\em Demonstratio Math.}, 11(1):225--232, 1978.
\newblock \href{https://doi.org/10.1515/dema-1978-0121}{doi 10.1515/dema-1978-0121}.

\bibitem{Kovacich}
Joshua Kovacich.
\newblock M\"obius tests at any subpower level do not force primes.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2612.05749v1}{Hexagon
2612.05749v1}, 2026.

\bibitem{LP}
G{\"u}nter Last and Mathew~D. Penrose.
\newblock {Poisson} process {Fock} space representation, chaos expansion and
  covariance inequalities.
\newblock {\em Probab. Theory Related Fields}, 150(3--4):663--690, 2011.
\newblock \href{https://doi.org/10.1007/s00440-010-0288-5}{doi
  10.1007/s00440-010-0288-5}.

\bibitem{Lewis}
Antony Lewis.
\newblock Soft-edge extremal theory for Fourier sign uncertainty and
the Cohn--Elkies bound.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2612.00838v2}{Hexagon
2612.00838v2}, 2026.

\bibitem{Murakami}
Teruaki Murakami.
\newblock The sharp factor two in rare Bernoulli product approximation
and Erd\H{o}s--Straus witness avoidance.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2612.01937v1}{Hexagon
2612.01937v1}, 2026.

\bibitem{Olver}
F.~W.~J. Olver.
\newblock {Airy} and related functions.
\newblock Chapter 9 of the {NIST Digital Library of Mathematical Functions},
  2026.
\newblock Version 1.2.9, \url{https://dlmf.nist.gov/9}.

\bibitem{Reich}
Jasper Reichardt.
\newblock M{\"o}bius cancellation in {Bombieri}'s asymptotic sieve: {Global}
  cancellation does not force primes, cancellation at level {$x^\alpha$} does.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2612.01296v1}{Hexagon
  2612.01296v1}, 2026.

\bibitem{Salazar}
Andr\'es M. Salazar.
\newblock Prime supports and vanishing in restricted coprime representations.
\newblock Preprint, \href{https://arxiv.org/abs/2611.10059}{arXiv:2611.10059}, 2026.

\bibitem{Selberg}
Atle Selberg.
\newblock Lectures on sieves.
\newblock In {\em Collected Papers}, volume~II, pages 65--247. Springer-Verlag,
  Berlin, 1991.

\bibitem{Wakid}
Muhamad Wakid.
\newblock Central {M\"obius} divisor sums and the square-root transition in
  {Goldbach}'s problem.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2612.04274v1}{Hexagon
  2612.04274v1}, 2026.

\bibitem{Weeks}
Alben Weeks.
\newblock Explicit polynomial and Rankin--Selberg bounds for the
two-residue and twin Jacobsthal functions.
\newblock Preprint, \href{https://hexagonmath.org/pdf/2611.01457v1}{Hexagon 2611.01457v1}, 2026.

\bibitem{ZM}
Mario Ziller and John F. Morack.
\newblock Divisibility in paired progressions, Goldbach's conjecture, and
the infinitude of prime pairs.
\newblock Preprint, \href{https://arxiv.org/abs/1706.00317}{arXiv:1706.00317}, 2017.

\end{thebibliography}
\end{document}